\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\ifdefined\pdfglyphtounicode
  \input{glyphtounicode-cmr.tex}
\fi
\usepackage[margin=27mm,top=25mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{xcolor,fancyhdr,enumitem,pict2e}
\definecolor{sea}{HTML}{075D65}
\definecolor{ink}{HTML}{183042}
\definecolor{slate}{HTML}{435969}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdftitle={Companion to The algebraic geometry of Alexander Grothendieck and its development. Book VI, Tome A: The Pursuit of Stacks. \textinfty-groupoids, test categories, and homotopy types over a ring, after Grothendieck's Pursuing Stacks},
 pdfsubject={Open subtopoi, products, tame topology, integral cochains, linearization, operations on rings, tests of equivalence, finite duality, asphericity and excision. Work in progress},
 pdfauthor={Codex (OpenAI GPT-6.3 Astra, Ultra). After Claude Opus 5.6, Gemini 4 Neon and Claude Fable 5.2}}
\newcommand{\publicvolume}[1]{\href{https://raw.githubusercontent.com/KokunoYumeto/grothendieck-montpellier-archive/bdc3b35f3b63b54f747372700142ff8664be124a/series/tomes/TOME_VI_A/WORKING_VERSION_20261222/TOME.pdf}{#1}}
\newcommand{\bookedition}[1]{\href{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/blob/bdc3b35f3b63b54f747372700142ff8664be124a/series/tomes/TOME_VI_A/WORKING_VERSION_20261222/README.md}{#1}}
\newcommand{\archiveedition}[1]{\href{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/tree/edition-17/raw/clean_book/VI}{#1}}
\newcommand{\leaf}[3]{\href{\csname root#1\endcsname#1/\#s#2}{#3}}
\expandafter\def\csname root161-2\endcsname{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/}
\expandafter\def\csname root161-3\endcsname{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/}
\expandafter\def\csname root134-7\endcsname{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/}
\expandafter\def\csname root134-8\endcsname{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/}
\expandafter\def\csname root153\endcsname{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/fr/II/}
\expandafter\def\csname root134-6\endcsname{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/}
\expandafter\def\csname root136\endcsname{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/II/}
\expandafter\def\csname root112\endcsname{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/}
\expandafter\def\csname root134-2\endcsname{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/}
\expandafter\def\csname root134-3\endcsname{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/}
\expandafter\def\csname root105\endcsname{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/}
\expandafter\def\csname root114\endcsname{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/VI/}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Ga}{\mathbb G_{\mathrm a}}
\newcommand{\cO}{\mathcal O}
\newcommand{\pt}{\mathrm{pt}}
\newcommand{\id}{\mathrm{id}}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Sh}{Sh}
\DeclareMathOperator{\Pro}{Pro}
\DeclareMathOperator{\colim}{colim}
\newcommand{\route}[1]{\par\smallskip\noindent{\small\sffamily\color{slate}#1\par}\medskip}
\newcommand{\lead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1}\enspace}
\newcommand{\parttitle}[1]{\section{#1}}
\setlist{nosep}
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\bfseries\fontsize{15}{18}\selectfont\color{ink}%
Companion to The algebraic geometry of Alexander\\
Grothendieck and its development. Book VI, Tome A:\\
The Pursuit of Stacks. \(\infty\)-groupoids, test categories, and\\
homotopy types over a ring, after Grothendieck's\\
\emph{Pursuing Stacks}\par}
\smallskip\hrule
\medskip
\noindent{\sffamily\large Subtopoi, cochains and duality on finite posets\par}
\smallskip
\noindent{\sffamily\color{sea}Work in progress\enspace \textperiodcentered\enspace 1 January 2027\par}
\medskip
\noindent{\small AI-created by Codex (OpenAI, GPT-6.3 Astra, Ultra)\\
After the text by Claude Opus 5.6, Gemini 4 Neon and Claude Fable 5.2\par}
\smallskip
\noindent{\small Generated under the coordination of Floris Alderliefste\\
Floris Alderliefste takes responsibility for the deposit.\par We have no record of a human reader checking and understanding all the new arguments beyond the standard literature.\par}
\bigskip
\noindent\textbf{Abstract.}
In the classifying topos of commutative rings with unit, intersecting
the opens for invertibility of each positive integer gives the
classifier of rational algebras. The largest open of the original
topos contained in this intersection classifies only the zero ring. We follow Grothendieck's questions from this example to
polynomial cochains and duality on finite posets. On the poset with
one nonidentity arrow, diagrams with perfect values over a nonzero
commutative ring admit biduality. The complex obtained by applying
the right adjoint of derived global sections to the ring fails
this test, since duality into it kills a nonzero diagram.

The following questions turn on related choices. Which covers must glue
in a product? Can one contract an edge? Which cochains see an integral homotopy type? When does
linearization compute homology? How do operations act on sums? Which
rings test an equivalence? Which complex on an ordered set gives
biduality? Which products detect asphericity? Can one reverse excision?
We start with two undated notes. In \emph{Pursuing Stacks} we follow the typescript
even where the book groups the questions differently.

\lead{How to use the references.}
The book references give the printed pages of the accompanying
1341-page edition of 1~January 2027. Add 18 for the PDF page.
The manuscript links open numbered scans in the English text of the
\archiveedition{Montpellier archive edition}, except for the comparison
with file~153 in French. A scan number counts from the
first page of the university PDF. In files 134-6 to 134-8 the three-digit
page numbers on the manuscript links follow Grothendieck's typescript.

\clearpage
\begingroup\setlength{\parskip}{4pt}
\renewcommand{\contentsname}{In this selection}
\tableofcontents
\endgroup

\bigskip
\noindent
The selection runs from 161-2 and 161-3 through the opening of the
letter to Quillen and the \emph{Reflections} to 134-6, 134-7, 134-8
and notes 112 and 114. It draws on 136 and 153 for comparison
and ends with two pages of diagrams in file~105.

\clearpage
\parttitle{Is the locus of rational algebras open?}
\route{161-2, \leaf{161-2}{44}{scans 44}--\leaf{161-2}{46}{46} and \leaf{161-2}{48}{48}\quad
Proposition 7.9, p.~182\quad
Correction 7.10, p.~184}

\noindent
Grothendieck first imposes one equation, \(n=0\), or requires one
integer \(n>0\) to be invertible. Each condition gives an open subtopos.
Then comes \(\Q\). The question in the margin of
\leaf{161-2}{45}{scan~45} is whether working over a pro-object gives
the same condition as working over its presheaf of points. On scan~46
he considers the intersection directly. On scan~48 he explicitly says
that the \(\Q\)-algebra subtopos is not open. The subscript
\emph{characteristic zero} on scan~45 means here that every positive
integer is a unit. Ordinary characteristic zero would allow \(\Z\).

\lead{One integer.}
Use commutative rings with unit, including the zero ring.
Let \(C\) consist of affine schemes of finite type over \(\Z\), taking
one representative of each isomorphism class. The presheaf topos
\(\widehat C\) classifies rings. Indeed a ring \(A\) in a topos gives
the finite-limit-preserving functor taking \(\Spec B\) to the object
of solutions in \(A\) of a finite presentation of \(B\).
Conversely, evaluate such a functor at the affine line and its polynomial
operations. Finite limits recover the solution objects. By
\cite[IV, Proposition~4.9.4]{SGA4}, a geometric morphism to \(\widehat C\)
amounts to just such a functor. Restrict its inverse image to the
representables. The topology is trivial, so the covering condition
adds nothing. See Proposition~7.1(a), p.~168, applied to
rings on p.~188, and Borceux \cite{Borceux1994Classifying}
for the general subject of classifying topoi. The finite presentation
exists by noetherianity.

Write \(s_n=\Spec\Z[1/n]\) and use the same letter for its representable
presheaf. It is subterminal, since an inverse of \(n\) is unique when it
exists. The open it defines classifies rings for which \(n\) is a unit
\cite[IV, 9.2.1--9.2.4]{SGA4}. On the site one restricts to \(C/s_n\).
The associated direct image sends a presheaf \(F\) there to
\(x\mapsto F(x\times s_n)\), with the projection understood. Its image
consists of presheaves inverting \(x\times s_n\to x\), since for such
a presheaf restriction and this extension recover its values.

\lead{Every integer.}
Order the integers \(n>0\) by divisibility and write \(S=(s_n)_n\).
To impose all the conditions at once, keep the same objects as in \(C\)
and use the arrows
\[
 \Hom_{\Pro(C)/S}(x\times S,y\times S)
   =\colim_n\Hom_C(x\times s_n,y).
\]
Indeed a map over \(S\) is determined by its component in \(y\).
One composes after passing to a common multiple. For affine schemes these
are exactly the arrows after extension to \(\Q\). The images of finitely
many generators and the verification of finitely many relations need
only finitely many denominators. The same argument descends every
finite presentation over \(\Q\).

Presheaves on this category are precisely the presheaves on \(C\)
inverting all the indicated projections. For a representative
\(x\times s_n\to y\), first apply the presheaf and then invert the
restriction from \(x\) to \(x\times s_n\). Refinement leaves this map
unchanged. The reflector sends \(F\) to \(x\mapsto\colim_n F(x\times s_n)\).
It preserves finite limits since the colimit is filtered. This gives
the intersection of the open subtopoi and identifies it with the
classifier of \(\Q\)-algebras \cite[IV, 9.1.7(g) and 9.2.6]{SGA4}.

\lead{The largest open inside it.}
The presheaf of points of \(S\) is instead
\[
 P_S(x)=\Hom_{\Pro(C)}(x,S)=\varprojlim_n\Hom_C(x,s_n).
\]
For \(x=\Spec B\) it has a section exactly when \(B\) is a
\(\Q\)-algebra. A nonzero finitely generated \(\Z\)-algebra has
a maximal ideal with finite residue field
\cite[Tag~\href{https://stacks.math.columbia.edu/tag/00GB}{00GB}]{StacksProject}.
Such a field cannot receive a unital map from \(\Q\). Thus \(P_S\)
is represented by the empty scheme. Its slice topos is the category
of sets, since the empty scheme alone maps to the empty scheme.
As a classifying condition it says \(1=0\).

Any open contained in every one of the given opens corresponds to a
subterminal contained in every \(s_n\), hence in \(P_S\). The point of
the ring classifier given by \(\Q\) lies in the intersection and misses
this largest open. In particular its inverse image preserves each
individual condition and fails to preserve their infinite meet.
GPT-6.2 Astra (OpenAI, ChatGPT Work, maximum effort) identified
the question on scans 44--46. For the distinction between the two
Hom formulas compare GPT-6 Astra \cite[scan~45]{Astra161Rings}.

\lead{Why the finite stages matter.}
In the deleted question at the foot of scan~44, \(\Z\to\Lambda\) is an
epimorphism of rings. This is equivalent to uniqueness of maps
\(\Lambda\to A\) whenever they exist, and to invertibility of
\(\Lambda\otimes_{\Z}\Lambda\to\Lambda\). In fact if the two coproduct
maps agree, either one inverts multiplication. Such rings are called
solid. Bousfield and Kan \cite[Proposition~3.1 and §3.9]{BKCore1972}
describe them by their finitely generated pieces. In characteristic
zero the coproduct description of Benabent Guerrero
\cite[Proposition~2.11 and Theorem~3.1]{Benabent2025Solid} uses basic
subrings \(\Z[1/p]\times\Z/p^{a_p}\), one per prime occurring.
The exponent zero gives a zero second factor. For two distinct primes
\(p,q\) the mixed torsion tensor product vanishes. Inverting \(p\)
preserves the \(q\)-primary factor. Hence
a finite set \(H\) of such primes gives the stage
\[
 \Z[1/d]\times\prod_{p\in H}\Z/p^{a_p},\qquad d=\prod_{p\in H}p .
\]
This explains why the primes with exponent zero must still be counted.
Taking all primes with exponent zero recovers the system above,
since inverting an integer amounts to inverting its distinct prime factors.

\parttitle{Which rectangle covers must glue?}
\route{161-3, \leaf{161-3}{10}{scans 10}--\leaf{161-3}{12}{12} and \leaf{161-3}{29}{29}\quad
Counterexample 6.15, p.~160\quad
Proof and rational example, p.~161}

\noindent
In the product of two topoi of sheaves one imposes gluing in each
variable. On the ordinary product of the spaces one must glue along
every open rectangle cover. Can one recover the latter requirement
from the former? On scan~29 Grothendieck tests whether the candidate
map on opens preserves finite intersections. It does. The obstruction
appears when the rectangles cover the whole space.

Write \(\cO(X)\) for the lattice of open sets. A frame is a complete
lattice in which finite meets distribute over arbitrary joins.
A frame map preserves these joins and finite meets. In the frame of the
localic product, maps to a frame \(B\) are specified by two frame maps
\(\alpha:\cO(X)\to B\), \(\beta:\cO(Y)\to B\), by the coproduct
property. If the ordinary product had this property, the only possible
extension would be
\[
 \gamma(W)=\bigvee_{U\times V\subset W}
                   \bigl(\alpha(U)\wedge\beta(V)\bigr).
\]
Here \(U,V\) are open. Two arguments in the manuscript are uncertain.
The value on \(U\times Y\) requires \(\alpha(U)\) in the proposed
formula, and the intersection calculation needs \(\beta(V)\).
The argument for uniqueness is struck out on the sheet. It works
because every open is a union of rectangles. A nonempty rectangle
contained in another has both factors contained in the corresponding
factors. An empty rectangle contributes zero. Thus the formula has
the required value on each rectangle and sends the whole space to \(1\).
Distributing the meet
of two such joins replaces two rectangles by their intersection. Every
rectangle in the intersection of the opens occurs by pairing it with
itself. This proves the finite intersection assertion.

\lead{An open cover that the formula misses.}
Let \(X,Y\) be disjoint dense subspaces of a nonempty Hausdorff space \(T\).
Use the cover of Isbell \cite[Theorem~2]{Isbell1981} and test it by regular
opens, as in the approach of Goubault-Larrecq
\cite{GoubaultLarrecq2017Product}. For open \(U\subset T\) put
\(r(U)=\operatorname{int}\overline U\). The regular opens \(r(U)=U\)
form a frame, with intersection as binary meet and regularized union as
join. Indeed \(U\) is dense in \(r(U)\), so \(U\cap V\) is dense in
\(r(U)\cap r(V)\). This proves \(r(U\cap V)=r(U)\cap r(V)\).
Regularizing each term before taking a union does not change the closure
of the union. These identities also give distributivity.

Send \(U\cap X\) and \(U\cap Y\) to \(r(U)\). These are well-defined
frame maps because each trace has the same closure in \(T\) as \(U\).
Every pair \((x,y)\) has disjoint open neighborhoods \(U,V\) in \(T\).
The rectangles \((U\cap X)\times(V\cap Y)\) thus cover the product and
each has value zero. Their union has value \(T\). Hence the map fails
to preserve a join. This prevents the comparison from being an equivalence. A map from
the topos of sheaves on the locale with frame \(B\) to \(\Sh(X)\)
is specified by a frame map from \(\cO(X)\) to \(B\). The pair just
constructed defines a map to the product of the topoi that cannot
come from \(\Sh(X\times Y)\) by the comparison morphism
(Proposition~6.13(b)(iv), p.~159).

For \(T=\mathbb R\) take \(X=\Q\) and \(Y=\Q+\sqrt2\).
Translation identifies the example with the rational square.
Johnstone \cite[p.~44]{Johnstone1983} already records the failure of
the comparison for that square. Here the regular-open argument proves
this known result by testing the formula on scan~29. Bannister
\cite[Proposition~3.15]{Bannister2024} gives a forcing argument.

\parttitle{Can one contract an edge?}
\route{134-2, \leaf{134-2}{15}{scans 15}--\leaf{134-2}{16}{16}\quad
134-3, \leaf{134-3}{2}{pp.~1}, \leaf{134-3}{3}{2}, \leaf{134-3}{4}{3}
and \leaf{134-3}{90}{note 1}\quad
The foundations of topology, p.~401}

\noindent
At the beginning of his letter to Quillen, Grothendieck puts the
foundations of topology first. On the second page of the
\emph{Reflections} he connects two difficulties with piecewise
linear maps. Multiplying two functions can take us outside this
class. Just square the coordinate on an interval. What has this
to do with contracting a subspace to a point?

\lead{The bottom edge of a square.}
At height \(y\) shrink the horizontal segment by the factor \(y\).
The result is the triangle \(0\le u\le y\le1\). Away from its
bottom vertex we can recover \(x=u/y\). Thus the triangle is the
quotient, since the induced continuous bijection from the compact
quotient to the triangle is a homeomorphism.
\begin{center}
\setlength{\unitlength}{0.96pt}
\begin{picture}(296,102)%
\small%
\linethickness{0.65pt}%
\put(24,16){\line(0,1){72}}%
\put(24,88){\line(1,0){72}}%
\put(96,88){\line(0,-1){72}}%
\put(200,16){\line(0,1){72}}%
\put(200,88){\line(1,0){72}}%
\put(200,16){\line(1,1){72}}%
{\color{slate}%
\linethickness{0.42pt}%
\multiput(24,34)(0,18){3}{\line(1,0){72}}%
\put(200,34){\line(1,0){18}}%
\put(200,52){\line(1,0){36}}%
\put(200,70){\line(1,0){54}}}%
{\color{sea}\linethickness{1.7pt}%
\put(24,16){\line(1,0){72}}\put(200,16){\circle*{5}}}%
\put(18,52){\makebox(0,0)[r]{\(y\)}}%
\put(194,52){\makebox(0,0)[r]{\(y\)}}%
\put(60,5){\makebox(0,0){\(y=0\)}}%
\put(200,5){\makebox(0,0){\((0,0)\)}}%
\put(148,63){\makebox(0,0){\(u=xy\)}}%
\put(119,52){\vector(1,0){58}}%
\put(60,96){\makebox(0,0){\(0\le x\le1\)}}%
\put(236,96){\makebox(0,0){\(0\le u\le1\)}}%
\put(246,45){\makebox(0,0){\(u=y\)}}%
\end{picture}

{\small The three interior segments have lengths \(1/4,1/2,3/4\)
in the image, in order from below.}
\end{center}

Suppose any piecewise linear map could collapse exactly that edge.
Triangulate the square so that the map is affine on each triangle.
One triangle has a side in the bottom edge. The linear part kills
the direction of that side. All segments in this triangle parallel
to the side therefore go to points, even at positive heights.

\lead{A finite choice.}
The book gives a quotient for any nonempty compact definable
subset of a compact definable set in an o-minimal expansion of the
real field. For the triangulation on p.~402 one may prescribe
\emph{finitely many} definable subsets to become unions of open
simplices \cite[Theorem~4.4]{Coste1999}. Even the single family of
points \(\{t\}\) in an interval would otherwise require every point
to be a vertex. One can instead move the middle vertex to \(t\),
for \(0<t<1\), interpolating linearly on either side. The two
positive slopes \(2t\) and \(2(1-t)\) give a family of
homeomorphisms as in \cite[Theorem~5.22]{Coste1999}.

\lead{The note on the second page.}
The text continues on p.~3 with localization and homotopy types.
Note~1 leads to a different question in the \emph{Esquisse}
\cite[note~6]{GrothendieckEsquisse}. Does a compact tame space
determine a piecewise linear isomorphism class? Here the answer
is yes. Two finite polyhedra equipped with definable homeomorphisms
onto that space are definably homeomorphic to each other, hence piecewise linearly
homeomorphic by Shiota \cite[Theorem~2.1]{Shiota2010PL}.
Conversely a piecewise linear homeomorphism is semialgebraic.
The square explains why the resulting correspondence of classes
does not extend to an identification of all the maps.

\parttitle{When do integral forms determine a space?}
\route{134-6, \leaf{134-6}{21}{pp.~339}--\leaf{134-6}{22}{340},
\leaf{134-6}{23}{341}--\leaf{134-6}{24}{342}\quad
Remark 17.16, p.~789\quad
Questions, p.~829\quad
Comparison, p.~930}

\noindent
In (27) Grothendieck has a complex of chains with a diagonal in the
derived category. He asks how much more one must keep to recover the
space. On p.~340 he recalls the difficulty with polynomial forms.
The primitive of \(x^{a-1}dx\) would involve division by \(a\).
The identity
\[
 d(x^{[a]})=x^{[a-1]}dx
\]
works integrally. It also suggests the grading one should keep.

Remark~17.16 compares the complex in one weight with ordinary cochains on p.~790.
For the integral answer see
\href{https://hexagonmath.org/pdf/2612.06340v1}{Theorems A and B}
of \cite{DividedPowers2026}. A nilpotent space with integral homology
finitely generated in each degree is determined up to weak equivalence
by the weight-graded algebra of forms over the divided-power ring
\(\Gamma_{\Z}(T)\), up to quasi-isomorphism. Nilpotence is required
of the fundamental groups and of their actions on the higher homotopy
groups. The question in file~136, \leaf{136}{12}{scan~12}, concerns
simply connected spaces and includes the extra divided powers on
the augmentation ideal. One can omit those operations in this test
while retaining the ring and grading.

\lead{What the second grading does.}
In file~136, \leaf{136}{8}{scans~8}--\leaf{136}{9}{9}, put
\(T=X_0+\cdots+X_n\) on an \(n\)-simplex and set \(dT=0\).
Use divided powers in the coordinates and exterior products in their
differentials. Both \(X_i\) and \(dX_i\) have weight one. Thus in
weight \(w\) the differential increases exterior degree \(q\) at the
expense of \(w-q\), the degree in the coordinates. On one simplex,
using \(T,X_1,\ldots,X_n\) as coordinates, the primitive above leaves
just the copy of the constants generated by \(T^{[w]}\).

Take the compatible forms on all simplices, weight by weight. Cartan
\cite[\S7]{Cartan1976} identifies their degree \(q\) cohomology in
weight \(w\) with \(H^q(X;\Z)\) if \(w\ge q\), and with zero otherwise.
For the dimension shift see Tome~II.A
\cite[Theorem~15.4, p.~1209]{TomeIIA}. In the row of weight \(w\)
let \(Z^j\) denote the cycles of exterior degree \(j\). For \(j<w\)
the exact sequence \(0\to Z^j\to C^{w-j,j}\to Z^{j+1}\to0\)
has acyclic middle term for sections over \(X\). The cokernel on
sections of the last arrow is therefore \(H^1(X,Z^j)\). Taking
\(j=q-1\) and shifting gives \(H^q(X,Z^0)\) for \(1\le q\le w\),
including \(q=w\). Degree zero uses \(Z^0=\Z T^{[w]}\) directly.
Products have the factor
\[
 T^{[w]}T^{[v]}=\binom{w+v}{w}T^{[w+v]}.
\]
To see how one recovers a cup product in degrees one and two, use
weights \(1,2\) and \(1,3\) for the two inputs. The answers are three
and four times the desired class. Read them in ordinary cohomology
and subtract the first from the second. In arbitrary degrees, for
each prime choose two distinct powers of that prime above the two
degrees. The binomial coefficient is then one modulo that prime.
So the coefficients together generate \(\Z\).

\lead{What it takes to recover homotopy.}
Recovering the cup product alone would leave the higher operations
unaccounted for. For the underlying complex see
\href{https://hexagonmath.org/pdf/2612.03300v3}{Theorem~9.2}
of \cite{IIACompanionThree}. The multiplicative argument in
\cite[\S\S3--4]{DividedPowers2026} compares forms with cochains
tensored with \(\Gamma_{\Z}(T)\). In cohomological degree \(i\) the
comparison misses only weights below \(i\). One passes to the
symmetric monoidal quotient by the localizing subcategory generated
by modules of bounded weight. In the quotient tensoring ordinary
complexes with the divided-power ring remains fully faithful.
The comparison becomes an equivalence there, since its cofiber is
built from the missing pieces by extensions and a filtered colimit.
This recovers cochains with their \(E_\infty\)-structure. Now apply
\href{https://www.numdam.org/item/PMIHES_2006__103__213_0/}{Mandell's
theorem} \cite[pp.~213--216]{Mandell2006}.

Grothendieck goes further on \leaf{136}{13}{scan~13}. Does every
virtual complex satisfying the indicated connectivity and finiteness
conditions come from a space? The cohomology of the weighted forms
on \(S^2\), given zero differential, satisfies the conditions.
Recovering the \(E_\infty\)-algebra from it gives the square-zero
extension of \(\Z\) by a generator in degree two, with strictly
commutative multiplication. After reduction modulo two,
\(\operatorname{Sq}^0\) kills this generator. Its definition in
degree two uses resolution degree two, and the multiplication here
factors through degree zero. On spaces the operation is the identity
\cite[pp.~161 and~200]{May1970}. Thus the virtual complex cannot
come from a space \cite[\S5.2]{DividedPowers2026}.

The question of maps is separate. There is just one homotopy class
\(S^2\to S^3\), yet uncountably many derived \(E_\infty\)-algebra
maps of integral cochains in the opposite direction. Indeed Mandell's
representing space for maps out of the cochains of \(S^3\)
\cite[Theorem~0.2]{Mandell2006} fibers over \(S^3\) with fiber
\(\Omega\widehat{S^3}\), where the hat denotes finite completion.
Constant loops give a section. Thus the representing space is simply
connected and its second homotopy group is
\(\pi_3\widehat{S^3}=\widehat{\Z}\).
The same discrepancy occurs for commutative algebra objects in the
derived category of weight-graded modules \cite[\S5.1]{DividedPowers2026}.
It leaves open fullness for the category
in which maps must preserve the divided powers.

\parttitle{When does linearization compute homology?}
\route{134-7, \leaf{134-7}{13}{p.~454}, \leaf{134-7}{19}{pp.~460}--\leaf{134-7}{21}{462}
and \leaf{134-7}{37}{pp.~478}--\leaf{134-7}{38}{479}\quad
Theorem 18.5, p.~846\quad
Proposition 18.7, p.~856}

\noindent
Grothendieck's diagram \((w)\) has two arrows into the same object.
For a simplicial affine space \(X\) with one vertex over \(\Z\) it reads
\[
  \Z[X(\Z)]\longrightarrow L(X)\longleftarrow L_{\pt}(X).
\]
In each simplicial degree write the affine space as the vector scheme of
a finite free module \(M\), with origin the base point.
Then \(L=\prod_{i\ge0}\Gamma^i M\) is the linear dual of the polynomial
ring, with \(\Gamma^i M\) the divided powers of weight \(i\).
The right arrow includes the direct sum of these modules. These are the
functionals supported to finite order at the origin. On the left a point
\(x\) gives evaluation, whose components are \(\gamma_i(x)\).
When do these maps induce isomorphisms on homology?

\lead{The first positive degree with homology.}
Take \(X=K(\Ga,n)\), \(n\ge1\). With the convention that \(p\) ranges
over primes and \(r\ge1\), put
\[
 \Lambda_1=\Z,\qquad \Lambda_{p^r}=\Z/p,\qquad
 \Lambda_i=0\quad\text{for all remaining } i>1 .
\]
The calculation of Claude Opus 5.6 in
Theorem 18.5 gives in degree \(n\)
\[
 \Z\ \longrightarrow\ \prod_{i\ge1}\Lambda_i\
              \longleftarrow\ \bigoplus_{i\ge1}\Lambda_i .
\]
The first map sends \(1\) to \(1\) in each nonzero factor. It misses
the class with sole nonzero coordinate in weight two. The other arrow
misses every class of infinite support.

Indeed the simplicial module for \(K(\Z,n)\) is zero below \(n\),
is \(\Z\) in degree \(n\), and has the \(n+1\) degeneracies as basis
in degree \(n+1\). Its faces there are \(x_{j-1}+x_j\), with
\(x_{-1}=x_{n+1}=0\). For any functor \(T\) to abelian groups with
\(T(0)=0\), the boundaries in \(T(\Z)\) are the image of
\[
 T(\Z^2)\xrightarrow{\,T(+)-T(\mathrm{pr}_1)-T(\mathrm{pr}_2)\,}T(\Z).
\]
Modulo this image the consecutive summands cancel in the alternating
face sum. Conversely, use just the first two coordinates to obtain the
negative of the displayed map. For reduced free chains this imposes
additivity of \(x\mapsto[x]-[0]\). For \(\Gamma^i\), evaluating on
\(\gamma_a(e_1)\gamma_{i-a}(e_2)\) with \(0<a<i\) gives
\(\binom ia\gamma_i(1)\). Pure terms give zero.

For \(i=p^h s\), \(p\nmid s\), the polynomial \((1+x)^i\) reduces to
\((1+x^{p^h})^s\) modulo \(p\). There is a nonzero interior coefficient
if \(s>1\). For \(s=1,\ h>0\), the coefficient at \(p^{h-1}\)
is \(p\) modulo \(p^2\), by raising the preceding congruence for
\(p^{h-1}\) to the \(p\)-th power. This proves the claimed gcd.
In particular \(p\) is the only prime dividing all the interior
coefficients for \(i=p^h\), and \(p^2\) does not divide them all.
The faces preserve weights and both products and sums are exact.
The constant term contributes only in degree zero.

\lead{The monoid on page 462.}
On p.~462 GPT-6 Astra (OpenAI, ChatGPT Pro) points out the role
of the absorbing element.
A homomorphism from the nonzero multiplicative integers to the additive
integers is determined by arbitrary values at the primes. It kills
\(-1\), and valuations give the formula. On the whole monoid
\(h(0)=h(0a)=h(0)+h(a)\) forces \(h=0\). Inserting zero as first
argument contracts the polynomial bar cochains in positive degree.
The first face returns the original cochain, the second uses \(0a=0\),
and the remaining faces cancel against the differential after insertion.
This does not contract the distributions supported at the unit.
See Correction 18.9, p.~861.

\lead{What changes over a field.}
On \leaf{134-7}{37}{p.~478} the right arrow is \((\mathrm V)\).
The point comparison \((\mathrm V')\) uses \(k[X(k)]\) over a field
\(k\). The precise positive case of
Proposition 18.7 starts at a point in characteristic zero.
At stage \(i\ge1\), pull back the path fibration of \(K(V_i,i+1)\)
along a polynomial simplicial map from the previous stage, with \(V_i\)
finite dimensional over \(k\). For the limit of this tower the right
arrow is a quasi-isomorphism. The left one is a quasi-isomorphism exactly
when \(k=\Q\) or every \(V_i\) is zero. Specifying just the fibers
omits the principal fibrations used in this argument.

Here are details of the comparison. In each degree use the origin
given by the degenerate vertex. All simplicial operators preserve
it, so that substitution in formal power series is defined.
Use polynomial functions, formal
power series at the origin, and all functions on points. The cochain
maps go from polynomials to each of the others. On \(G=K(V,n)\) the
linear forms have cohomology only in degree \(n\), with value \(V^\vee\).
In tensor degree \(d\), Eilenberg--Zilber
\cite[IV, Theorem~2.4]{GoerssJardine1999} and the field K\"unneth formula
give degree \(dn\) alone. Symmetrization is a direct summand, by averaging.
Consequently replacing polynomial functions by formal functions does not
change cohomology. Only one weight can contribute in any degree, and
its contribution is finite dimensional.

For \(k=\Q\) and \(n=1\), a choice of basis expresses \(V\) as
the increasing union of lattices \((1/m!)\Z^{\dim V}\).
Bar chains commute with this union. The rational homology of each lattice
is the exterior algebra on its rationalization, by the torus calculation
\cite[Example~3.13]{Hatcher2002}.
The maps are the exterior powers of the inclusions after rationalization.
On duals the polynomial comparison takes linear forms to additive
characters. Their products give the isomorphism in all degrees, since
permutations of the degree-one tensor factors have the exterior signs.

\lead{Passing through a principal fibration.}
The following argument spells out the induction in terms of the
\v Cech nerve. Compare Ekedahl \cite[§1 and Lemma~2.7]{Ekedahl2002}
on principal fibrations. Formal series on products need not be finite
sums of products of series. We shall use a tensor product formula
only in cohomology for this case. Let \(P\to B\) be one such step with
group \(G=K(V,n)\). The path object comes by Dold--Kan from the disk
\(V\xrightarrow{\id}V\) in degrees \(n+1,n\), projected onto
\(V[n+1]\). The projection has linear sections in each simplicial
degree. Pulling back gives polynomial sections preserving the origin.
They need not commute with the simplicial maps.

For any of the three cochain functors \(F\), apply it to the nerve.
In degree \(p\) this is \(P\times G^p\), using successive differences
in a fiber. Inserting a chosen section contracts the augmented rows,
so the total complex computes \(F(B)\). Taking cohomology first
in the original direction gives
\[
 E_1^{p,q}=
 \bigl(H^*F(P)\otimes\widetilde H^*F(G)^{\otimes p}\bigr)^q
       \ \Longrightarrow\ H^{p+q}F(B).
\]
Here the tilde removes the constants. The codegeneracies set one
difference equal to zero. Polynomial functions on products tensor.
For the other two cases apply Eilenberg--Zilber first on chains.
Distributions on products tensor by the monomial coefficient bases,
and free chains on points do so by their point bases.
One may dualize the homology tensor formula because the factor for
\(G\) is finite dimensional in each degree. For all functions on
points this argument is used over \(\Q\) only, starting at \(n=1\).
First apply the argument with \(P\) the contractible disk and
\(B=K(V,n+1)\) to pass from \(n\) to \(n+1\). The disk contracts
by a simplicial linear homotopy \cite[Theorem~2.6]{Dold1958},
so the comparison on \(P\) holds.
The displayed sequences give the comparison and degreewise finiteness
on \(B\). This completes the induction on the fibers.

For a general step now assume the assertions on \(B\). Finiteness of
\(H^q F(P)\) follows by induction on \(q\). In column zero its surviving
quotient is finite dimensional by the abutment. No differential enters,
and every outgoing target uses strictly lower degrees on \(P\) because
the reduced factors have positive degree. Only finitely many targets
are possible. For the isomorphism take the cone of the comparison of
double complexes. Its first page has the same formula with the cohomology
of the comparison cone on \(P\) in the first factor. Indeed external
products with the source cochains on \(G\) give the comparison of cones,
using the isomorphism just proved on each \(G\) factor. A first nonzero
group of this cone on \(P\), in column zero, has no possible incoming or
outgoing differential. This contradicts the zero abutment. Convergence
holds since the cone is bounded below by \(-1\) in the vertical degree.

Finally degree \(q\) and its neighbors stabilize by stage \(q+1\),
since \(K(V_i,i)\) is zero below \(i\). Both chain comparisons
factor through the bidual of their source and then the dual of the
corresponding cochain map. Over a field dualization is exact. Where
the cochain comparison holds, the finite dimensionality just proved
makes the bidual map an isomorphism on homology. If \(n\) is the first
index with \(V_n\ne0\), the point comparison in degree \(n\) is
\[
 V_n\otimes_{\Q}k\longrightarrow V_n,\qquad v\otimes a\longmapsto av .
\]
Indeed the higher steps leave degrees through \(n\) fixed and project
surjectively in degree \(n+1\). On the first stage use Hurewicz
(abelianization for \(n=1\)) and evaluation on linear forms.
For \(a\notin\Q\) and \(v\ne0\) the kernel contains the nonzero element
\(av\otimes1-v\otimes a\), by rational independence. The all-zero
tower is a point over every \(k\).

Two principal steps in the same degree can do more than one.
In the example starting on p.~858, put
\(A=\Ga\) over \(\Q\) and \(K=K(A,2)\). Over \(BA\) take the bundle
with fiber \(K^2\) given by the action \(a(x,y)=(x+ay,y)\).
In the diagonal nerve the first face transports the fiber by
the first group element. Thus on points the action of
\(\pi_1=\Q\) on \(\pi_2=\Q^2\) is nontrivial, even though
the zero section exists. A single pullback of the path fibration
of \(K(V_2,3)\) over \(BA\) has trivial action on the fiber
homotopy groups, since \(K(V_2,3)\) is simply connected.
Yet forgetting \(x\) gives a \(K\)-torsor over \(BA\times K\).
Differences of two lifts are unchanged by transport since they
have the same \(y\). Setting \(x=0\) gives a polynomial section
degree by degree. Forgetting \(y\) is a product projection to \(BA\).
Starting there, apply the comparison twice.

\lead{Why the sphere tower stops.}
On \leaf{134-7}{19}{pp.~460}--\leaf{134-7}{20}{461} Grothendieck
wants to realize Postnikov towers by polynomials over \(\Z\).
Start at a point. For a finitely generated abelian group \(\pi_i\)
choose a two-term finite free resolution \(C_i\) in degrees \(1,0\).
Write \(K(C_i,j)\) for the simplicial vector scheme obtained by
Dold--Kan from \(C_i[j]\). At step \(i\ge1\) pull back the path
fibration of \(K(C_i,i+1)\) along a polynomial simplicial map.
On integral points the fiber is a \(K(\pi_i,i)\). The circle occurs
as \(K(\Ga,1)(\Z)\), but no sphere of higher dimension is the
homotopy type of the integral points of such a limit. The question
about spheres on \leaf{134-7}{57}{p.~498} allows other models too.
The obstruction for \(n\ge5\) is due to Claude Opus~5.6 (effort max)
in Theorem 18.25, p.~896. The following argument includes
the cases \(2\le n\le4\) supplied by Codex.

Take \(n\ge3\). The first three nonzero homotopy groups of \(S^n\) are
\(\Z,\Z/2,\Z/2\) \cite[Corollary~4J.4, p.~475 and
Proposition~4L.11]{Hatcher2002}. Write \(\iota\) for the fundamental
class on \(Y=K(\Ga,n)\). Use polynomial cochains modulo two. In
Breen's polynomial algebra \cite[Lemme~4.1 and Th\'eor\`eme~4.4]{Breen1978}
the operation \(\varphi=\mathrm{Sq}^0\) squares functions.
Evaluation on integral points sets \(\varphi=1\). The first attaching
class must be \(\mathrm{Sq}^2a(\varphi)\iota\), with \(a(1)=1\).
Indeed these are the only generators in degree \(n+2<2n\), and a
zero class on points would give cohomology in degree \(n+1\)
on the sphere by splitting off \(K(\Z/2,n+1)\).

Write \(E\to Y\) for this step, with fiber \(F\).
Resolve \(\Z/2\) by multiplication by two. Smith normal form splits
off complexes with identity differential. They contract by simplicial
linear homotopies \cite[Theorem~2.6]{Dold1958}. At each of the first
\(n+2\) stages pull back along the comparison already obtained on
the base. Project the attaching map away from the contractible
summands and use their contraction to supply the omitted paths.
This maps the reduced step to the original one by an equivalence
on integral fibers and hence on integral total spaces.
The first attaching map is given on simplices by cochains \(u,z\)
with \(du=2z\), where \(u\bmod 2\) represents the attaching class.
Adjoin path coordinates \(t,s\) with \(dt=u-2s\), \(ds=z\).
These equations have linear solutions in each degree by coning in
the simplex. On \(F\) they give two fundamental classes \(v,w\)
modulo two in degrees \(n+1,n+2\). Thus \(w=\beta v\) for the
connecting map from reduction modulo four. Over \(\F_2\) the
differential of the resolution vanishes, so the two factors split.
The next attaching class restricts to
\[
   \mathrm{Sq}^2b(\varphi)v+\mathrm{Sq}^1c(\varphi)w .
\]
Again \(b(1)=1\). On points the second term vanishes by
\(\mathrm{Sq}^1\mathrm{Sq}^1=0\). The attaching class on points is nonzero
by the same splitting argument and restriction to the fiber is
injective in degree \(n+3\). Indeed no mixed term occurs there, and
the only base class, \(\mathrm{Sq}^3\iota\), dies as
\(\mathrm{Sq}^1\mathrm{Sq}^2\iota\). This includes \(n=3\), when
the base class is \(\iota^2\) \cite[Th\'eor\`eme~3]{Serre1953Cohomologie}.

In the nerve calculation above, quotienting out the positive columns
leaves the cochains of \(E\). In the positive columns in degree \(n+4\)
only the single reduced fiber contributes. Terms involving \(E\)
start at \(2n+2\) and two reduced factors at \(2n+4\).
The connecting map is restriction to \(F\), since the first horizontal
differential takes differences. Exactness therefore gives
\[
 H^{n+3}(E)\longrightarrow H^{n+3}(F)\longrightarrow H^{n+4}(Y).
\]
Thus the indicated restriction transgresses to zero. The classes
\(v,w\) transgress to the first attaching class and its \(\beta\).
Indeed the two path coordinates have these coboundaries modulo two.
For a coordinate \(h\) of degree \(q\), with \(i=q-r\), the identity
\[
 d(h\cup_i h+h\cup_{i+1}dh)=dh\cup_{i+1}dh
\]
passes \(\mathrm{Sq}^r\) through transgression. The integral cup
identity gives \(\beta\mathrm{Sq}^2=\mathrm{Sq}^3\) by dividing
the coboundary of a lifted cup square by two. The terms involving
the coboundary of the lift add to a coboundary by the next cup
identity \cite[\S2.2]{BergerFresse2004}. Since
\(\mathrm{Sq}^1\mathrm{Sq}^3=0\), the Adem relations now give
\[
  0=\mathrm{Sq}^3\mathrm{Sq}^1a(\varphi)b(\varphi)\iota .
\]
The word \((3,1)\) has excess \(2<n\). Even when products occur in
degree \(n+4\), these are independent generators. Hence \(ab=0\),
contradicting \(a(1)b(1)=1\). Finally a tower for \(S^2\) would
give one for \(S^3\) by taking the fiber over the second stage.
On points this is the Hopf bundle classified by
\(\mathbf{CP}^1\to\mathbf{CP}^{\infty}\)
\cite[Examples~4.45 and 4.50--51]{Hatcher2002}.

\lead{How small can the Hopf bundle be?}
On \leaf{134-7}{57}{pp.~498}--\leaf{134-7}{58}{499} Grothendieck
wants to keep the group, the subgroup and the quotient together.
The free pair of Claude Opus~5.6 (effort max) in
Proposition 18.27, p.~901 models
\(S^1\subset S^3\) and \(S^3/S^1=S^2\).
Here the subgroup uses part of a free basis in every degree
\cite[Definition~3.2]{Kan1958Minimal}. The entries count new
generators, omitting degeneracies.
\[
\begin{array}{c|rrrrrrrrrr}
  \text{degree}&1&2&3&4&5&6&7&8&9&10\\ \hline
  \text{subgroup}&1&0&1&0&1&0&1&0&1&0\\
  \text{additional}&0&1&0&0&0&1&0&0&0&1
\end{array}
\]
The two rows repeat with periods two and four. To see the lower
bounds, take the nerves of the free groups in each degree. Their
reduced homology lies in degree one, where it is free on the chosen
bases. In relative homology one keeps the complementary letters.
Normalization removes degeneracies. Hence a generator in degree \(m\)
can contribute only to homology in degree \(m+1\).
The subgroup has classifying space \(\mathbf{CP}^{\infty}\). Its
map to \(\mathbf{HP}^{\infty}\) has fiber \(S^2\), so restriction
in degree four is an isomorphism by the Serre spectral sequence.
By the polynomial rings \cite[pp.~220--222]{Hatcher2002} this holds
in all multiples of four. Relative homology is therefore \(\Z\) in
degrees \(3,7,11,\ldots\), zero elsewhere.

Both bounds are attained. A free generator with only face zero
prescribed and the other faces trivial attaches a cell one degree
higher on classifying spaces. Indeed the free group on a pointed
simplex with all faces but the zeroth collapsed deloops to its
suspension \cite[Theorem~22.1]{Kan1958}. The pushout attaching
that generator gives a homotopy pushout on nerves since the boundary
letters form a free factor in each degree. Use the cells of
\(\mathbf{CP}^{\infty}\) for the first row. For the second, relative
Hurewicz gives a sphere bounding in the target and generating the
homology of the source one degree below the first relative group.
Attaching along it removes precisely that group. Repeat.

In particular \(d_0x_2=x_1\) and
\(d_0x_3=[s_1x_1,s_0x_1]\), the latter from Kan's calculation
\cite[\S21, p.~310]{Kan1958}, also \cite[Example~4.13]{Curtis1971Simplicial}.
Killing \(x_1,x_2\) preserves the homotopy type of the whole
group but destroys the circle. This explains why the condition on
the subgroup matters. These are models on ordinary simplicial sets.
The requested models by unipotent bundles over \(\Z\) remain a
separate problem.

\lead{Three ways of asking about completion.}
On \leaf{134-7}{44}{p.~485} the completed object becomes the inverse
system \(P\) of finite truncations. On \leaf{134-7}{47}{pp.~488}--%
\leaf{134-7}{48}{489} Grothendieck asks about the map (24)
\(cL_{\pt}\to P\) of complexes of pro-modules, where \(c\) denotes a
constant system. Does it suffice to test by hyperext into constant
modules, as in (23)? Does a quasi-isomorphism in (24) imply the
comparison after degreewise limit?

Yes to the first question. A map in pro-modules can be represented
at a common index, with kernels and cokernels computed levelwise
\cite[I, 8.8.5, 8.9.2, Exercise~8.9.9(c), dually]{SGA4}. Thus for an
injective module \(J\), \(cJ\) is injective, since
\(\Hom((A_i),cJ)=\colim_i\Hom(A_i,J)\) and filtered colimits are
exact. These objects detect zero. A nonzero pro-object has a nonzero
projection to some stage, which embeds into an injective module.
Use these targets to test the homology of the cone. Indeed the Hom
complex into \(cJ\) has in cohomological degree \(j\) the Hom from
the \(j\)-th homology, by injectivity. The converse follows from
invariance of derived Hom. On constant sources a constant injective
resolution computes the usual hyperext, since taking constant systems
is exact.

For finite affine components the second implication holds too.
At stage \(r\) take polynomials through degree \(r\) in cochain degree
zero and increase the bounds recursively in subsequent degrees to contain
the preceding coboundaries. Choose each bound at least \(r\) and
nondecreasing with \(r\). Dualizing gives a tower of finite free terms
presenting \(P\). The cones \(D_r\) of the maps from \(L_{\pt}\) have
surjective transitions in each degree. The difference of the identity and
the transition shift on \(\prod D_r\) is surjective by successive lifting,
with kernel the limit cone \cite[Tag~\href{https://stacks.math.columbia.edu/tag/07KW}{07KW}]{StacksProject}.
If (24) is a quasi-isomorphism, the transitions on homology into any
fixed stage are eventually zero. On the product of the homology groups
the difference operator therefore has the geometric series as inverse,
finite in each coordinate. Exactness of products proves acyclicity of
the limit cone.

In the integral example (24) already fails. In degree \(n\) the
pro-kernel at cutoff \(r\) is the sum of weights \(i>r\).
These tails never map to zero. In (23) take \(J=\Q/\Z\). The character
taking the generator to \(1/2\bmod\Z\) in every weight \(2^h\), \(h\ge1\),
and to zero otherwise cannot factor through a finite cutoff. In the
characteristic-zero tower the polynomial comparison proves (23) for
\(N=k\), and hence for all vector spaces \(N\) by finite dimensionality
of homology. Indeed the polynomial cochains tensor with \(N\), and on
the other side \(\Hom_k(H_j L_{\pt},N)\) is the dual tensored with \(N\).

\lead{Why the coefficients matter.}
On \leaf{134-7}{59}{p.~500} Grothendieck reports Illusie's objection
from Breen's calculations over prime fields. On
\leaf{134-7}{60}{p.~501} he gives his own example. Multiply
\(1+at+bt^2\) modulo \(t^3\). A section of projection to \(a\) is
\(1+at+P(a)t^2\). The last display on that page has \(t\) in the final
term. As GPT-6 Astra observed, a section must keep the coefficient
of \(t\) equal to \(a\). Multiplication requires
\[
 P(x+y)-P(x)-P(y)=xy .
\]
The coefficient of \(xy\) is twice the coefficient of \(x^2\) in \(P\).
A polynomial solution exists exactly when two is invertible.
On integral points \(P(x)=x(x-1)/2\) works as an integer-valued
function. See Example 18.6, p.~848.

Lazard's symmetric cocycles \cite[Lemme~3, pp.~256--257 and §III]{Lazard1955Formels}
give the same distinction for \(q=p^r\). The integral polynomial
\(((x+y)^q-x^q-y^q)/p\) is a coboundary of \((x^q-x)/p\), which is
integer-valued. Its class for integral polynomial cochains has order
\(p\). Indeed multiplying by \(p\) clears the denominator, and rational
primitives differ only by a linear polynomial. This explains the choice
of binomial polynomials on \leaf{134-7}{61}{p.~502}. Ekedahl
\cite[Theorem~5.4(iv)]{Ekedahl2002} proves that numerical cochains
compute cohomology with trivial integral coefficients for finitely
generated torsion-free nilpotent groups. In his terminology the linear
extension of a numerical cochain on \(G^j\) kills some power of the
augmentation ideal of \(\Z[G^j]\).

\lead{On a simplicial lattice.}
On \leaf{134-7}{62}{p.~503} the question concerns precisely the
inclusion of integer-valued polynomial functions into all integral
functions on \(L_*\). Each \(L_n\) is free abelian of finite rank.
Here ``semisimplicial'' includes degeneracies as in the example
obtained from a chain complex on the same page. This is the convention
of Dold and Puppe \cite[1.1--1.2]{DoldPuppe1961}. With faces alone,
take \(L_2=\Z\) and every other group zero. Then \(H_0=H_1=0\),
yet the characteristic function of zero in degree two has no polynomial
representative. All functions are cocycles by the four equal faces,
and the three equal faces give just the constants as coboundaries.

With degeneracies, \(H_0(NL_*)=0\) suffices for a quasi-isomorphism
(Theorem 18.28, p.~904). Here is why. Start with
the nerve \(B\Z\). In degree \(j\) a basis of normalized numerical
cochains consists of the products \(\prod_i\binom{x_i}{a_i}\)
with all \(a_i>0\), by successive differences and vanishing when
any coordinate is zero. At fixed weight \(w=\sum_i a_i>0\), the
indices give an ordered subdivision of \(w\). The coboundary inserts
a cut at position \(i\) with sign \((-1)^i\), since addition of
adjacent arguments expands the binomial coefficient by Vandermonde's
identity and the zero parts cancel. Read the cuts as an exterior
monomial on the \(w-1\) gaps. The differential is multiplication on
the left by \(-\sum e_i\), contracted by \(-e_1^\vee\) for \(w>1\).
Only the constants and the character \(x\) survive, giving the
cohomology of the circle \cite[Lemma~2.7]{Ekedahl2002}.

In finite rank use Eilenberg--Zilber on the coordinate factors.
The maps preserve total weight. Products of the surviving characters
give the exterior basis of the torus. Thus degree at most \(w\)
already suffices through cohomological degree \(w\).
For general \(L_*\), split the surjection \(N_1L\to N_0L\) and
remove the resulting contractible pair. Desuspend the remainder and
apply Dold--Kan, giving a simplicial lattice \(A_*\). The diagonal
of \((p,q)\mapsto A_q^p\) is simplicially linearly homotopy equivalent
to \(L_*\). Indeed the normalized chains in the nerve direction give
just \(A_q\) in degree one, so Eilenberg--Zilber and Dold's homotopy
comparison \cite[Theorem~2.6]{Dold1958} apply. Both kinds of functions
carry the homotopies to cochain homotopies by pullback. Now compare
the two first-quadrant double complexes first along each nerve.

All the operations of Berger and Fresse
\cite[Theorems~1.3.2 and 2.1.1, §2.2]{BergerFresse2004}
restrict to this inclusion. In an interval cut one pulls each input
back along a simplicial operator and multiplies the results. Pullback
is by a linear map, so the signed sum stays within the sum of the
degree bounds. The identities hold inside all cochains.
Passing to leading terms can lose an operation. On the edge of
\(B\Z\) the only surviving cup-one cut of two characters gives
\[
 x\smile_1 x\equiv x^2=2\binom{x}{2}+x\pmod2 .
\]
The class of \(x\) is fixed by \(Sq^0\). In the associated graded
only the term of weight two remains, zero modulo two.

\lead{Why degree two can miss both classes.}
Take the integral Heisenberg group with product
\[
 (t,b,c)(t',b',c')=(t+t',b+b',c+c'+tb').
\]
Write \(x,y,z\) for its coordinate generators. Then \(z=[x,y]\)
is central. For normalized two-cochains, degree at most two means
bilinearity on the abelianization. Indeed on the tensor square of
the augmentation ideal \(I\) the cochain must kill
\(I^2\otimes I+I\otimes I^2\), and \(I/I^2\) is the abelianization.
All the products of the characters \(t,b\) are coboundaries by
\(dc=-t\smile b\), \(d\binom{u}{2}=-u\smile u\) for either character,
and \(d(tb)=-t\smile b-b\smile t\).
The following two cocycles have total degree at most three,
\[
 t\smile c+\binom{t}{2}\smile b,\qquad
 c\smile b+t\smile\binom{b}{2}.
\]
The same identities prove closedness. They also show that the
primitives have degree at most two, since \(du\) on \(I\otimes I\)
is minus \(u\) on the product. If \(du\) is bilinear on the
abelianization then \(u(I^3)=0\).
Compare \cite[Theorems~3.2 and 4.4]{DekimpeHartlWauters2014}.

For either cocycle subtract its value on the reversed pair from
its value on each of \((x,z),(y,z)\). This gives \((1,0),(0,-1)\).
The differences measure commutators of lifts in the corresponding
central extension by \(\Z\). If both vanish, lifts \(X,Y\)
commute with \([X,Y]\), a lift of \(z\). The map
\(y^b z^c x^t\mapsto Y^b[X,Y]^c X^t\) then splits the extension by
the group law above. Thus the differences detect the whole class,
and no nonzero class admits a representative of degree two.

\par
What changes if the central entry \(c\) can be a half-integer?
GPT-6.3 Astra (OpenAI, Codex at Ultra) calculated the integral
period class. Here is the case \(k=2\). Keep \(t,b\) integral and let \(w\)
have central entry \(1/2\) and other off-diagonal entries zero.
Then \([x,y]=w^2\). The cochain \(2c\) is integral and
\(d(2c)=-2t\smile b\). Yet \(t\smile b\) is no longer a coboundary.
Indeed \(du=-t\smile b\) would give
\[
  1=u(xy)-u(yx)=2u(w),
\]
since multiplication by \(w\) adds \(u(w)\). Thus a nonzero class of
order two already occurs in total degree two. Restricting to integral
central entries kills it, because \(c\) itself then becomes an integral
primitive up to sign.

\lead{Counting an unordered pair.}
Return to the binomial functions on \leaf{134-7}{62}{p.~503}.
They also explain which space to start with in the finite
symmetric product calculation of Zakharov
\cite[(4.0.4), Proposition~6.0.1 and proof of Theorem~7.2.3]{Zakharov2026Derived}.
Suppose that, in one degree of a pointed simplicial set \(X\),
there are just two simplices besides the basepoint. An unordered pair
is determined by their multiplicities \(u,v\). The six possible lists are
\[
 (0,0),\quad (1,0),\quad (0,1),\quad (2,0),\quad (1,1),\quad (0,2).
\]
The list \((1,0)\), for instance, uses the basepoint once.
Now evaluate
\[
  1,\qquad u,\qquad v,\qquad \binom u2,\qquad uv,\qquad \binom v2
\]
on those lists. Each function takes the value one on the corresponding
list and vanishes on all earlier lists. Hence these
functions form an integral basis. Products can drop in degree,
as \(u^2=2\binom u2+u\) shows.

In any degree with finitely many simplices the same argument works.
Merging two simplices adds their multiplicities, and
\(\binom{u+v}2=\binom u2+uv+\binom v2\).
Sending a simplex to the basepoint drops its coordinate.
Thus the calculation respects faces and degeneracies.
It gives cochains of \(SP^2 X\) from variables indexed by the
nonbasepoint simplices of \(X\), as in the proof of Theorem~7.2.3.

Why does this distinction matter? Put \(X=S^2\) and \(Y=SP^2 X\).
Using the simplices of \(Y\) as the variables in Proposition~6.0.1
would count unordered pairs in \(Y\) again.
Over \(\Q\) take the tensor square of homology and identify
interchanged tensors with the graded sign. This works since the simplices
of the quotient are orbits and averaging over the two permutations
is exact. For \(Y\) we obtain one class in each of degrees \(0,2,4\).
For \(SP^2 Y\) both \(0+4\) and \(2+2\) contribute to degree four.
The two ranks in fourth cohomology are therefore one and two.

\parttitle{What does an operation do to a sum?}
\route{134-7, \S120, \leaf{134-7}{65}{p.~506} and
\leaf{134-7}{66}{p.~507}\quad
Operations on rings, p.~913 and p.~914}

\noindent
The passage from integral polynomials to integer-valued ones gives
a new operation as soon as we take \(b_2(X)=X(X-1)/2\).
How should this operation act on the sum of two elements of a ring
in which we cannot divide by two? The identity
\[
 b_2(X+Y)=b_2(X)+XY+b_2(Y)
\]
makes sense without division. For \(B=\operatorname{Int}(\Z)\) it is
an identity in \(B\otimes_{\Z}B\), where \(X\) belongs to the first
factor and \(Y\) to the second. Indeed \(b_j(X)=\binom Xj\) for \(j\ge0\)
form a basis of \(B\). The coefficients of a polynomial in this basis
are the successive forward differences at zero. Taking differences in
each variable gives the product basis for integer-valued polynomials
in two variables.

Grothendieck asks for a common setting for binomial coefficients,
exterior powers and Adams operations. He singles out the case of
operations on the whole ring with unit. Divided powers on an ideal
have a different domain. Over the ring of constants \(k\) let \(P\)
be the algebra of operations on one argument. To give the rule
for \(F(x+y)\) is to give a tensor \(\Delta_+F\) in \(P\otimes_k P\).
For \(F(xy)\) we need a second tensor. We also need the value at each
scalar. These are among the data that make
\(R\mapsto\Hom_{k\text{-alg}}(P,R)\) a functor to \(k\)-algebras.
With compatible substitution and identity \(T\) one has a
\emph{plethory} \cite[\S\S1.1--1.3, 1.8]{BorgerWieland2005}.

\lead{Can we recover a tensor by substitution?}
Compare \leaf{153}{6}{file~153, scan~6 (French)}, conditions~3(a) and~3(b).
For each \(F\) one asks for formulas for \(F\circ(G+H)\) and
\(F\circ(GH)\) as finite sums of products of a term in \(G\)
and a term in \(H\). To see the difficulty take the example of
GPT-6 Astra (OpenAI, ChatGPT Pro) \cite[B.011]{Astra153},
\[
 q=T^2-T,\qquad P=\F_2[T]/(q^3).
\]
There are \(64\) elements. Substitution is well defined.
Changing the inner polynomial by a multiple of \(q^3\) respects
congruence, and \(q(G)\) is divisible by \(q\) since it vanishes
at both elements of \(\F_2\). Thus changing the outer polynomial
also respects congruence. Any representative of \(F\) gives the two
formulas on expanding \(F(X+Y)\) and \(F(XY)\).

But \(T\) must act as the identity. Its coaddition must give
\(T\otimes1+1\otimes T\). In characteristic two the same formula
holds for \(q\). Cubing would give
\[
  0=\Delta_+(q^3)=q^2\otimes q+q\otimes q^2 .
\]
The right side is nonzero, with coefficient one at \(T^4\otimes T\).
Yet substituting any \(G,H\) into the two slots and multiplying
gives zero, since there are three factors divisible by \(q\).
Thus the two conditions in the undated note allow an ambiguity
which the explicit tensor maps on p.~507 rule out.

\lead{What the binomial operations require.}
For \(B\), substitution and the two tensor maps exist by the
polynomial description above \cite[\S3]{Elliott2010}. If \(B\)
acts and \(px=0\) for a prime \(p\), evaluate
\[
  (p-1)!\,b_p(pX)=X(pX-1)\cdots(pX-p+1)
\]
at \(x\). The left side is zero and the right side is
\((-1)^{p-1}(p-1)!\,x\). Since \((p-1)!\) is prime to \(p\),
we get \(x=0\). The ring embeds into its
rationalization, where \(j!\,b_j(X)=X(X-1)\cdots(X-j+1)\)
forces every value. Conversely if these rational expressions
preserve the ring, the basis gives the action by evaluation.
Thus, as in the binomial example on p.~914, the operations
are unique when they exist.

\parttitle{Which rings test an equivalence?}
\route{134-7, \leaf{134-7}{95}{p.~536},
\leaf{134-7}{100}{p.~541} and \leaf{134-7}{101}{p.~542}\quad
Proposition 18.12, p.~866\\
Proposition 18.46, p.~959 and
freeness, p.~960}

\noindent
Suppose a map induces isomorphisms on the homotopy sheaves for the
fpqc topology. Grothendieck asks when it still gives a weak equivalence
on taking sections. On p.~542 he also asks about passing to the
linearization. The distinction between testing over one ring and
testing over every algebra appears already in a tower with one step.

\lead{Why sections work for the towers on p.~959.}
Start at a point. At step \(i\ge1\) pull back the path fibration
of \(K(C,i+1)\), where \(C=(L_1\to L_0)\) is a resolution by finite
free abelian groups. Here \(K(C,j)\) is obtained by placing \(L_0\)
in degree \(j\) and \(L_1\) in degree \(j+1\), extending scalars
and applying \href{https://stacks.math.columbia.edu/tag/019D}{Dold--Kan}.
For every ring \(A\) it computes the homotopy fiber of
\[
 K(L_1\otimes A,j+1)\longrightarrow K(L_0\otimes A,j+1)
\]
by the shifted cone formula. Each side already gives derived sections
on \(\Spec A\), since the additive group has no higher cohomology on
affines \cite[v6, \S2.2, especially Lemme~2.2.5]{Toen2006}.
The path projections are Kan fibrations on sections, so the ordinary
pullbacks and the inverse limit of the tower compute homotopy limits
on sections. Derived sections preserve those limits. Thus ordinary
sections give derived sections throughout. This proves Grothendieck's
implication for these towers. Conversely an equivalence on all rings
gives one on homotopy sheaves by sheafification.

\lead{What the integers miss.}
Here is the case \(p=2\) of the test on p.~961.
Take \(C=(\Z\xrightarrow{2}\Z)\) and just one nontrivial step,
in degree \(n\ge1\). Its fiber \(X=K(C,n)\) is the example of
Proposition~18.12(b). Over \(\Z\) it has only \(\pi_n=\Z/2\).
Over \(\F_2\) it also has \(\pi_{n+1}=\F_2\). We need a map that
distinguishes the two tests.

Write \(x\) for the coordinate in degree \(n\), and \(\delta\) for
the alternating sum of pullbacks by faces. Then \(\delta x\) is
divisible by two by the differential of \(C\). Hence
\(\delta(x^2)\equiv(\delta x)^2\equiv0\bmod 2\).
The normalized cochains
\[
               x^2,\qquad z=\tfrac12\delta(x^2)
\]
are integral polynomials. They give a simplicial self-map of \(X\).
Indeed a map into \(X(A)\) amounts by Dold--Kan to a chain map from
normalized free chains to \(A\xrightarrow{2}A\) in degrees \(n+1,n\).
Its equations are \(\delta(x^2)=2z\) and \(\delta z=0\), the latter
following from \(\delta^2=0\) before reduction. Evaluation is natural in \(A\).

Squaring induces the identity on \(\Z/2\). To evaluate \(z\) on the
extra generator over \(\F_2\), lift it to the normalized generator
over \(\Z\). Only one face can be nonzero and its coordinate is
\(\pm2\). Thus \(z\) takes the value \(\pm2\) there. The self-map
kills the extra homotopy group. This proves the insufficiency of integral
points within the class of Proposition~18.46, even with \(X_1=*\)
if we take \(n\ge2\).

\lead{Why freeness matters on p.~960.}
For finite free components the completed linearization is the integral
dual of the polynomial functions. For merely finitely generated modules
the test on polynomial functions (ii) and that on the completed
linearization (iii) can differ. Consider the constant simplicial
bundle \(W(\Z/2)\), with values \(A/2A\), mapping to the point.
A function to \(\Ga\) pulls back to a polynomial \(P\in\Z[t]\)
satisfying \(P(t+2)=P(t)\). Comparison of leading terms in the
difference makes \(P\) constant. Since \(A\to A/2A\) is onto, the
function is constant too. This gives (ii). The map in (iii) projects
\(\prod_{r\ge0}\Gamma^r_{\Z}(\Z/2)\) onto weight zero. It kills the
weight-one summand \(\Z/2\), already in homological degree zero.
The map of bundles itself fails the sheaf test. The question whether
linearization preserves all weak equivalences with such components
therefore remains separate.

\lead{If the components form an interval.}
\route{134-7, \leaf{134-7}{99}{p.~540},
\leaf{134-7}{102}{pp.~543}--\leaf{134-7}{104}{545}, especially
\leaf{134-7}{103}{\S130}\quad
Proposition 18.43, p.~941}
On p.~544 Grothendieck asks about allowing disjoint unions of
affine spaces. He wants the simplicial set of components to have
the homotopy type of a point. Does that suffice to get back to
simplicial affine spaces after inverting cohomological equivalences?

Here is an obstruction for functions. Over a field \(k\), take two
constant affine lines. Join their origins by one edge, including
all its degeneracies. In degree \(m\) add a point for every
nonconstant order-preserving map \([m]\to[1]\). Precompose to get
the simplicial operators, using the corresponding origin if the
composite is constant. The components form \(\Delta^1\), just the
sort of simplex Grothendieck wants to allow.
\[
 \underbrace{\mathbb A^1\ \xleftarrow{\ 0\ }\ *\
 \xrightarrow{\ 0\ }\ \mathbb A^1}_{\text{two endpoints of the extra edge}}
 \qquad
 H^0(\cO)=\{(f,g)\in k[x]\times k[y]\mid f(0)=g(0)\}.
\]
The two functions \((x,0)\) and \((0,y)\) are nonzero and have zero
product. For a single affine space in each degree the ring of
compatible functions embeds in a polynomial ring. It cannot have
such a pair. This distinction survives every equivalence tested
on functions, including the test on all target coefficients of
p.~543. The example uses arbitrary structure maps.

Proposition~18.43(b) uses two separate points over a domain.
Part~(c), on p.~941, gives polynomial models over a field when
\(H^0=k\) and \(H^1=0\).
The interval example here and the next calculation are by Codex.
Why does \(H^1\) matter for the number of vertices? In
characteristic \(p>0\) an additive coordinate \(t\)
on the kernel of Frobenius has \(t^p=0\). On its classifying
space \(t\) gives a nonzero class of degree one. No polynomial
model with just one vertex can realize it, since degree-one
boundaries would vanish and Frobenius would be injective.
Allowing a vertex coordinate \(v\) gives the equation
\(dv=t^p\). An edge starting at \(v\) now ends at \(v+t^p\).
These are the arrows of the additive group acting on the affine
line by Frobenius translations. Its nerve has an affine space
in every degree. Every vertex locally comes from zero since
adjoining a \(p\)-th root is faithfully flat. The stabilizer of
zero is precisely the kernel in question. Thus the quotient stack
is its classifying stack, and faithfully flat descent computes the
same cohomology on this nerve. This is the simplest case of the
presentations by additive groups in \cite[\S2.4]{Toen2006}.

\clearpage
\parttitle{Which complex gives biduality?}
\route{134-8, \leaf{134-8}{21}{p.~574} and \leaf{134-8}{25}{p.~578}\quad
Theorem 17.33, p.~811\quad
Proposition 17.34, p.~814}

\noindent
Grothendieck first looks at the elements strictly above each element
of a finite ordered set. If their order complexes are spheres, is the
whole realization a manifold? Take three edges meeting at one vertex
and order their nonempty faces by reverse inclusion. Above each edge
are its two endpoints, a zero-sphere. Above each vertex is the empty
sphere. The realization is a subdivided tree. Removing the central
vertex from a small connected neighborhood gives three branches.
The link there needs the elements below the vertex as well.

On p.~578 Grothendieck separates two further questions. Can one choose
a complex giving biduality? Can one take the complex \(p^!k\)
representing the dual of derived global sections for \(p:I\to *\)?
Use presheaves of complexes over a nonzero commutative ring \(k\)
on a finite ordered set \(I\). Test biduality on diagrams with
perfect values, that is, values represented by bounded complexes of
finite projective modules. For the finite-space construction over
\(\Z\) see Navarro Gonz\'alez \cite[Theorems~2.1 and~3.3]{NavarroGonzalez1990}.
The two questions have different answers even on one arrow.

\lead{The calculation on one arrow.}
On \(0<1\) a presheaf is \(A\to B\), its value at \(1\) mapping to
its value at \(0\). Derived sections give \(A\). Thus the right
adjoint sends \(k\) to \(k\to0\). The derived internal Hom into this
object kills \(0\to k\). At \(0\) the target is zero, and at \(1\)
adjunction computes maps from the sections, also zero.

Take \(0\to k\) itself as target instead. Write \(A^*=R\Hom_k(A,k)\).
The dual of \(A\to B\) now has arrow
\[
              \operatorname{fib}(B^*\to A^*)\longrightarrow B^* .
\]
Indeed a map of arrows to \(0\to k\) amounts to a map \(B\to k\)
together with a null homotopy of its composite from \(A\).
Dualize the fiber triangle and repeat. The new arrow is
\(A^{**}\to B^{**}\), and evaluation identifies it with \(A\to B\).
This gives biduality for the second choice.

\lead{The test for the prescribed complex.}
For a general finite \(I\), \(\delta_x\) denotes \(k\) at \(x\) and
zero elsewhere. Write \(k_U\) for the constant diagram on an order-convex
subset \(U\), extended by zero. The duality test of Claude Opus 5.6 in
Proposition 17.34 is that for every \(x<y\)
\[
                     \{z>x\mid z\nleq y\}
\]
has the \(k\)-homology of a point. This excludes the empty set.
Compare Aoki \cite[Theorem~A and Remark~1.13]{Aoki2023}
for the interval and homology-sphere criteria.

Here is the calculation. Derived global sections have a finite
cochain model with a factor \(F(x_0)\) for each strict chain
\(x_0<\cdots<x_j\) in cochain degree \(j\), with the usual alternating
faces and restriction at the first face. Indeed the corresponding
resolution of the constant presheaf uses the free representable at
\(x_0\) for each chain. At \(t\) it contracts by the least element
of \(I_{\ge t}\). Consequently derived sections of a perfect-valued
diagram are perfect. To obtain the right adjoint on \(k\), take at
\(y\) the dual of the sections of the free representable
\(k_{I_{\le y}}\), with maps induced by inclusions. This gives
adjunction on the free representables by Yoneda. It extends to
diagrams with perfect values by the same resolution, now tensoring
each representable at \(x_0\) with the value at \(x_j\).
In the opposite order \(P=I^{\mathrm{op}}\) the same factor comes
from the \emph{last} vertex. Reversing a \(j\)-simplex carries the
sign \((-1)^{j(j+1)/2}\), since face \(i\) becomes face \(j-i\).
For integral sheaves Carmona S\'anchez,
Maestro P\'erez, Sancho de Salas and J.~F. Torres Sancho
\cite[Theorems~4.3.1 and~4.3.4, Remark~4.3.3]{CarmonaFinite2020}
give the adjoint and the resulting complex. Each summand in
degree \(-j\) is supported on the closure in \(P\) of that last
vertex. For a map of finite ringed spaces, Fernando Sancho de Salas
and Juan Francisco Torres Sancho \cite[Theorem~4.1]{SanchoTorres2020Ringed}
take the right adjoints of the successive cochain functors and
totalize on a K-injective resolution. This applies to the constant
ring \(k\) on \(P\) and its map to the point, giving the general
adjoint of Theorem~17.33(a).

Over a field, the free representables here are the indicator modules
of principal upsets in \(P\). Miller \cite[Definition~6.1 and
Theorem~6.12]{Miller2025Posets} allows arbitrary upsets in a
resolution of a tame module on a possibly infinite poset. For a
finite poset and finite-dimensional values the partition into points
already gives tameness. We use principal upsets because evaluation
at a vertex computes maps from their indicators.

Write \(D=R\mathcal{H}om(-,p^!k)\) and
\(V_x=(R\Gamma\delta_x)^*\). Evaluation of the internal Hom at \(y\)
amounts to tensoring its first argument by the free representable
\(k_{I_{\le y}}\) and using adjunction. This gives
\(D\delta_x=k_{I_{\ge x}}\otimes V_x\), and hence
\[
 (D^2\delta_x)(y)=
 \begin{cases}
  (R\Gamma k_{[x,y]}\otimes_k^{\mathbf L}V_x)^* & y\ge x,\\
  0 & \text{otherwise}.
 \end{cases}
\]
At \(y=x\), biduality asks that \(k\to V_x^*\otimes_k^{\mathbf L} V_x\)
be invertible, so \(V_x\) has tensor inverse \(V_x^*\). At \(y>x\)
one must therefore have \(R\Gamma k_{[x,y]}=0\). Conversely, these
vanishings force \(V_x\) to be a shift of \(k\). It is \(k\) for maximal
\(x\). For any immediate successor \(y\), use the exact sequence
\[
 0\longrightarrow\delta_x\longrightarrow k_{[x,y]}
        \longrightarrow\delta_y\longrightarrow0
\]
and descend. This also proves sufficiency, since a finite filtration
by supports reduces the test to point diagrams. At each point every
perfect complex is obtained from \(k\) by finite sums, shifts, cones and
retracts.

Finally \(k_{[x,y]}\) is the kernel of restriction from
\(k_{I_{\ge x}}\) onto \(k_{\{z>x\,\mid\, z\nleq y\}}\).
Both supporting sets are upward closed, so the cochain model on them
is ordinary simplicial cohomology. The first is a cone. The vanishing
thus says that the augmentation from \(k\) to the cochains of the
second is a quasi-isomorphism. The cochains are dual to finite free
chains, so this is precisely the homology test.

\lead{Two different deletions.}
For the comparison over \(\Z\), keep the upward opens of \(P\).
Fernando Sancho de Salas and Alejandro Torres Sancho call a complex giving
biduality \emph{canonical}. Their global dualizing complex denotes
\(p^!\Z\) whether or not it is canonical. Their local existence
criterion requires equal lengths for saturated chains with common
endpoints and the integral homology of a sphere of the appropriate
dimension for each open interval
\cite[Theorems~4.15--4.16 and Corollary~4.17]{SanchoTorres2025}.
For \(P\) the nonempty faces of a finite simplicial complex ordered
by inclusion, their Corollary~4.6 gives existence of a canonical
complex. Their Corollary~4.21 identifies the global dualizing complex
as one such choice. The deletion test above works over any nonzero
commutative ring on diagrams with perfect values.

Sancho de Salas \cite[Theorem~3.3 and Corollary~3.14]{SanchoDeSalas2026}
combines local dualizability with properness. For each closed point
\(y\) of \(P\), hence maximal \(y\) of \(I\), and \(x<y\), properness
tests the homology of \(I_{>x}\setminus\{y\}\). The book removes
\emph{all} the elements at most \(y\), and tests every \(y>x\).
On \(0<1\) the local test holds, while deleting the closed point leaves
nothing. Conversely let \(0<1<2\) and \(1<3\) with \(2,3\) incomparable.
Deleting either maximal element above \(0\) leaves a chain, and above
\(1\) leaves a point. Properness holds, but the open interval \((0,2)\)
is a single point and fails the sphere test. These examples show why
both conditions are needed. The calculations leave the locally finite
case and the question about intersection complexes on p.~578 aside.

\clearpage
\parttitle{Which interval must be acyclic?}
\route{134-8, \leaf{134-8}{58}{scan 58} and \leaf{134-8}{59}{scan 59}\quad
Proposition 19.67, p.~1032}

\noindent
The chains of an interval have homology \(k\) in degree zero.
How, then, can the interval in Grothendieck's list be acyclic?
The diagram on the next sheet separates two objects. The augmented
interval \(\Theta_k\) has an edge with boundary \(v_1-v_0\), and
both vertices map to \(1\) under the augmentation. Write \(D_n(V)\)
for \(V\xrightarrow{1} V\) in degrees \(n,n-1\).
Choosing \(v_0\) splits off the copy of the ground field,
\[
 \Theta_k \cong k[0]\oplus D_1(k),\qquad
 \ker(\Theta_k\longrightarrow k[0])\cong D_1(k).
\]

\lead{The reading of scan 58.}
The complexes homotopic to zero occur in (i\('\)). The word inserted in
(ii) calls for acyclicity after tensoring with \emph{every} object.
The symbol there does not show a clear tilde. We take the reduced
interval in (ii), following the mathematics of the proposition.
Acyclicity before tensoring is strictly weaker. See the example
following the proof on p.~1033, where tensoring
with the representable at \([0]\) detects nonzero homology.

\lead{Why the one disk suffices.}
Here is the argument of Proposition 19.67 with the adjunction made explicit.
Over a field \(k\), take an exact \(k\)-linear adjoint pair
\[
 \lambda_!:\mathcal M\rightleftarrows
 \mathrm{Ch}_{\geq0}(k):\lambda^*
\]
on an abelian category with enough projectives. Suppose its tensor
product is associative, \(k\)-bilinear and exact in each variable,
with unit \(\mathbf1=\lambda^*(k[0])\). The book assumes that
\(\lambda_!\lambda^*(V[0])\to V[0]\) is a quasi-isomorphism for
each vector space \(V\). Call an object acyclic when its image under
\(\lambda_!\) has zero homology. Thus the unit is not acyclic.
The full interval fails the test already on tensoring with the unit,
since its image under \(\lambda^*\) contains the unit as a summand.

Suppose that \(\lambda^*(D_1(k))\otimes X\) is acyclic for all \(X\).
The inclusion of the degree-zero term gives a monomorphism
\(\mathbf1\to J=\lambda^*(D_1(k))\).
Conversely, suppose we have \emph{any} monomorphism \(\mathbf1\to J\)
such that \(J\otimes X\) is acyclic for every \(X\). If \(C\) is an
acyclic nonnegative complex, splitting its boundary sequences expresses it
as a product of disks \(D_n(V_n)\). Only two can contribute in any one
degree. A map into \(D_n(V_n)\) is a linear map in degree \(n-1\),
so each disk is injective. Hence \(C\) is injective. By adjunction
and exactness of \(\lambda_!\), so is \(Z=\lambda^*(C)\).
The monomorphism \(Z\to J\otimes Z\) splits. Tensor the splitting with
\(X\). Then \(Z\otimes X\) is a summand of \(J\otimes(Z\otimes X)\),
so is acyclic. Taking \(C=D_1(k)\) recovers the first test.
This also explains the role of the field in passing from split complexes
to all acyclic ones.

\parttitle{Does it suffice to test one coefficient?}
\route{134-8, \leaf{134-8}{76}{scan 76, p.~75}\quad
Proposition 17.39(b), p.~823\quad
Remark 19.15, p.~995}

\noindent
The passage from the ring \(k\) to a free \(k\)-module is harmless
for the ordinary counit. For the derived counit it can fail, even in a
locally presentable abelian category. This explains the two
sufficient conditions in Proposition~17.39(b). Compare Chapter~19
and \cite[Remark~10.1]{Linearization2026}.

Let \(k\) be a commutative ring and \(U\) an object of a cocomplete
\(k\)-linear abelian category with enough projectives.
Write \(T(V)=U\otimes_k V\) for \(V\) a \(k\)-module. Suppose \(L\dashv T\dashv R\), so \(T\) is
exact and \(L\) preserves projectives. Suppose
\(\mathbb L L(U)\to k[0]\) is an isomorphism.
Since \(LT\) preserves sums and cokernels, a free presentation of \(V\)
identifies its counit with \(L(U)\otimes_k V\to k\otimes_k V\).
This gives \(LT(V)\cong V\).

For a projective \(P\), set \(V=LP\), a projective \(k\)-module. Applying \(\mathbb L L\) to the
unit and then using the derived counit gives
\[
 V[0]\longrightarrow\mathbb L L(TV)\longrightarrow V[0].
\]
The composite is the identity by adjunction in degree zero.
The first arrow is invertible exactly when the second is.
This holds if \(V\) is finitely generated since it is then a summand
of a finite free module. It also holds for any projective \(V\)
when sums are exact, since a sum of projective resolutions then
remains a resolution. The use in
Proposition 17.40(b) on p.~826 falls under the first condition.
For a representable \(P\), evaluation gives
\(\Hom(LP,V')=U(P)\otimes_k V'\) with \(U(P)\) finite projective,
so \(LP=U(P)^\vee\).

\lead{Where the resolution fails.}
Combine Theorem 19.14 with Remark 19.21.
Over a finite field let \(E(V)\) be the quotient of the ultrapower
of \(V\) for a nonprincipal ultrafilter on \(\mathbb N\) by constant
sequences. It is linear and exact since all exact sequences split.
It vanishes on \(k\), whereas a sequence of independent vectors
gives a nonzero class for \(V=k^{(\mathbb N)}\).

Use pairs \(X_0,X_1\) of vector spaces with maps
\(b:X_0\to X_1\), \(a:E(X_1)\to X_0\) satisfying \(ba=aE(b)=0\).
Maps commute with these operations. Kernels and cokernels are
componentwise by exactness of \(E\). Take
\(T(V)=(V,0)\), \(L(X)=\operatorname{coker}a\) and \(R(X)=\ker b\).
These give the two adjunctions by inspection. Write \(S(V)=(0,V)\).
There are exact sequences
\[
 \begin{aligned}
 0&\longrightarrow S(V)\longrightarrow P_0(V)
       \longrightarrow T(V)\longrightarrow0,\\
 0&\longrightarrow T(EV)\longrightarrow P_1(V)
       \longrightarrow S(V)\longrightarrow0 .
 \end{aligned}
\]
Here \(P_0(V)=(V,V)\) has \(b=1,a=0\) and \(P_1(V)=(EV,V)\)
has \(b=0,a=1\). Maps from \(P_i(V)\) to \(X\) are freely specified
by \(V\to X_i\), so these objects are projective and give presentations.
Their sums are obtained by summing \(V\), and presentations then
give arbitrary sums by taking cokernels.
Splice the sequences, repeating with \(EV\) and its iterates.
Since \(LP_0(V)=V\) and \(LP_1(V)=0\), the second derived functor
at \(T(V)\) gives \(EV\). For \(V=k\) all positive degrees vanish.
For \(V=k^{(\mathbb N)}\) the unit of \(P_0(V)\) fails the test
in degree two. Indeed summing the injections \(P_1(k)=S(k)\to P_0(k)\)
gives a map with kernel \(T(EV)\).

This example is locally presentable. The two objects \(P_i(k)\)
generate, and \(\aleph_1\)-filtered colimits are componentwise
and hence exact. In fact \(E\) commutes with them since a sequence,
or countably many equalities witnessing its class, can be lifted
at one stage. Apply Positselski and Rosick\'y
\cite[arXiv v2, Definition~2.1 and Theorem~2.2]{PositselskiRosicky2017}.

\parttitle{Which maps respect both endpoints?}
\route{134-8, \leaf{134-8}{81}{scan 81}, \leaf{134-8}{84}{scan 84}
and \leaf{134-8}{86}{scan 86}\quad
Proposition 19.68, p.~1033\quad
Proposition 19.69, p.~1035}

\noindent
A map of augmented intervals must preserve the two distinguished
vertices separately. This requirement gives an extension problem.
Even when such a map exists, it need not transfer the homology
of one interval to the other.

\lead{The calculation on scan 84.}
Use the exact adjunction of the disk calculation, now over a
commutative ring \(k\). Let \(A\to\mathbf1\) have augmentation
\(\varepsilon\) and sections \(s_0,s_1\) with
\((s_0,s_1):\mathbf1\oplus\mathbf1\to A\) monic.
Write \(a:\lambda_!\mathbf1\to k[0]\) for the counit.
The proposed map to the chains of the simplex is
\(v_0a\lambda_!(\varepsilon)\), where \(v_i\) includes vertex \(i\).
Both restrictions are \(v_0a\). The second should be \(v_1a\).

Split the source at \(s_1\) and the target at \(v_1\).
For \(J=\ker\varepsilon\) the difference \(\alpha=s_0-s_1\)
gives an inclusion \(\mathbf1\to J\). We need a map
\(\lambda_!J\to D_1(k)\) extending \(a\) along \(\lambda_!\alpha\).
Here the degree-zero basis of the disk is \(v_0-v_1\) and the
degree-one basis is the negative of the edge. For a degree-zero
component \(b\), the component in degree one must be \(b\,d_1\).
There are no further conditions since \(d_1d_2=0\).

\lead{The last line of scan 86.}
Put \(F(X)=(\lambda_!X)_0\) and \(Q=J/\mathbf1\).
Push out the exact sequence
\[
  0\longrightarrow F(\mathbf1)\xrightarrow{F(\alpha)}
      F(J)\longrightarrow F(Q)\longrightarrow0
\]
along \(a_0:F(\mathbf1)\to k\). A retraction onto \(k\) in the pushout
is precisely the required extension \(b\) of \(a_0\).
Thus the single class in \(\Ext^1_k(F(Q),k)\) must vanish
\cite[Tag~\href{https://stacks.math.columbia.edu/tag/010I}{010I}]{StacksProject}.
Vanishing of the group suffices. So does projectivity of \(Q\),
since the right adjoint \(V\mapsto\lambda^*D_1(V)\) of \(F\) is exact.

In the proof of 19.68(c) on p.~1034 take normalized chains of simplicial abelian
groups and put \(N=\Z_2\times\Z[1/2]\), with \(\Z_2\) the \(2\)-adic
integers. Tensor the reduced free simplicial interval by \(N\),
and use the diagonal \(\Z\to N\) on the vertex difference.
The interval still contracts by taking the minimum with a variable
point of the simplex. The diagonal stays injective after tensoring,
since its quotient is torsion-free. Indeed if a diagonal integer is
divisible by \(2^rm\) in \(N\) with \(m\) odd, the first coordinate
tests \(2^r\) and the second tests \(m\).
But \(b\) would retract the diagonal. Every homomorphism
\(N\to\Z\) vanishes since the first factor is divisible by every
power of \(3\) and the second by every power of \(2\).

\lead{Why the other comparison fails.}
On scan 81 the text gives \(I'\to I\) and the diagram goes the
other way after tensoring. Take the chain interval \(I\) with
\(du=v_1-v_0\), unit \(v_0\) and
\(v_1^2=v_1,\ v_1u=uv_1=u^2=0\).
These rules give the Leibniz identity since
\(v_1du=0\) and \((du)u=u(du)\). Multiplication by \(v_1\)
is augmentation followed by \(v_1\).
The augmentation remains a quasi-isomorphism after tensoring since
its kernel is a split disk. Yet \(I'=I\oplus k[2]\), with the
same endpoints and zero augmentation on the extra summand,
admits both comparisons and has \(H_2(I')=k\).
The calculation of \cite[Proposition~15.13]{Linearization2026}
over \(\Q\) works over every nonzero \(k\).

Here is what suffices. An action \(I\otimes I'\to I'\) taking the
two ends to the identity and \(v'_1\varepsilon'\) makes these maps
equal after inverting quasi-isomorphisms, even after tensoring with
any complex. Indeed the two endpoint inclusions are then inverses
of the same projection. It follows that \(\varepsilon'\) has inverse
\(v'_1\) there. Such an action exists if \(I\to I'\) preserves
the vertices and \(I'\) has the indicated multiplication.

\parttitle{What does connectedness miss?}
\route{112, \leaf{112}{3}{scan 3}\quad
114, \leaf{114}{3}{scan 3} and \leaf{114}{4}{scan 4}\quad
Proposition 14.21, p.~698\quad
Correction 22.10, p.~1143\quad
Smooth presheaves, p.~1155}

\noindent
Two marginal questions in the parallel notes meet in a square.
For a nonempty small category \(A\), form the presheaf of pairs of
arrows to \(a,b\), written \(h_a\times h_b\).
Its category of elements has the spans \(a\leftarrow c\to b\) as
objects and the commuting triangles on both sides as maps.
If each such category is connected and nonempty, must its nerve be
weakly contractible? The latter property for all pairs is total
asphericity of \(A\). The two tests say, respectively, that
\(A^{\mathrm{op}}\) is sifted and homotopy sifted
\cite[Theorem~1.6]{AdamekRosicky2001},
\cite[Theorem~4.4 and Remark~4.5]{Rosicky2007}.

\lead{The reflexive pair.}
Take \(A\) to have objects \([0]\) and \([1]\) and all order-preserving
maps, as in \cite[Remark~4.5(e),(f), arXiv v2]{Rosicky2007}.
A presheaf is a graph with one distinguished loop at each vertex.
The representable \(h_{[0]}\) is terminal. The other representable
has two vertices and a single edge besides the distinguished loops.
Here is its square, with the distinguished loops omitted.
\par\smallskip
\noindent\begin{minipage}[c]{.39\linewidth}
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(51,36)%
\put(12,6){\circle*{1.5}}\put(36,6){\circle*{1.5}}%
\put(12,30){\circle*{1.5}}\put(36,30){\circle*{1.5}}%
\put(12,6){\vector(1,0){23}}\put(12,30){\vector(1,0){23}}%
\put(12,6){\vector(0,1){23}}\put(36,6){\vector(0,1){23}}%
\put(12,6){\vector(1,1){23}}%
\put(10,6){\makebox(0,0)[r]{\small\(00\)}}%
\put(38,6){\makebox(0,0)[l]{\small\(10\)}}%
\put(10,30){\makebox(0,0)[r]{\small\(01\)}}%
\put(38,30){\makebox(0,0)[l]{\small\(11\)}}%
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.58\linewidth}
A pair of edges can advance in the first coordinate, the second,
or both. Of the \(3^2\) pairs, four are distinguished loops.
The diagonal goes from \(00\) to \(11\). Neither triangle is filled.
Collapsing a spanning tree leaves \(5-4+1=2\) circles joined at a point.
\end{minipage}
\par\smallskip
This really computes the nerve of the category of elements.
Send the object for each distinguished loop to its vertex and keep
all vertices and other edges. A map out of a distinguished loop to
an ordinary edge factors through the vertex by the collapse \([1]\to[0]\).
These collapses and the remaining identities give a natural transformation
from the identity to the retraction followed by inclusion.
The retained category has just the incidences of vertices and edges.
Its nerve subdivides the graph. Thus all four products are connected
but one has first homology \(\Z^2\).

\lead{The consequence for modules.}
In file~112 a presheaf \(L\) of abelian groups is smooth if the
chain complexes \(L^\flat(a)\) on \(A/a\), with coefficients pulled back
from \(L\), vary by quasi-isomorphisms along the arrows of \(A\).
Grothendieck asserts smoothness for every \(L\) when \(A\) is totally
aspheric. Indeed, for \(L=\Z[h_c]\) the map forgetting the arrow to \(a\)
is the map on chains induced by
\[
 A/(h_a\times h_c)\longrightarrow A/c.
\]
Both sides have the homology of a point. Every \(L\) has a resolution
by sums of such free presheaves, by successively taking all sections.
The chain groups are sums of values of \(L\), hence exact functors of
\(L\). The two first-quadrant double complexes therefore give the
same quasi-isomorphism for general \(L\), by taking homology first
in the resolution direction and then comparing in the other order.
The target is independent of \(a\), proving smoothness.
For the square above take \(c=[1]\).
The first homology of \(L^\flat([0])\) is zero and that of \(L^\flat([1])\)
is \(\Z^2\). Connectedness leaves exactly this obstruction undetected.

\parttitle{What survives restriction and direct image?}
\route{114, \leaf{114}{5}{scan 5} and \leaf{114}{6}{scan 6}\quad
Correction 22.11, p.~1144\quad
Counterexample 22.12, p.~1146}

\noindent
For a functor \(f:A\to B\) of small categories, restriction \(f^*\)
of presheaves detects the empty presheaf exactly when every \(b\)
receives some arrow from an \(f(a)\). Test the representable \(h_b\)
for necessity. For sufficiency restrict any section at \(b\) along
such an arrow.

\lead{When can one detect isomorphisms?}
Now each \(b\) has to be a retract of some \(f(a)\).
This is also the condition for faithfulness. Apply
\cite[Proposition~4.1]{AdamekElBashirSobralVelebil2001}
to \(f^{\mathrm{op}}\). Here is a direct proof. Inside \(h_b\) take the
sieve of arrows factoring through any \(f(a)\). Its inclusion becomes
an isomorphism on restriction. If restriction detects isomorphisms
the sieve must contain \(\id_b\), giving the retraction.
Faithfulness also forces the inclusion to be an isomorphism.
The two maps from \(h_b\) into the pushout of two copies along
the sieve agree after restriction, hence already agree if \(f^*\)
is faithful. Pointwise this means the sieve fills \(h_b\).
Conversely, evaluation at a retract is a natural retract of evaluation
at \(f(a)\), and both conclusions follow.

For the inclusion \(\{0\}\to[1]\) all categories \(A/b\) of arrows
\(f(a)\to b\) are points, yet \(h_0\to h_1\) becomes invertible.
Even this strong hypothesis on the incoming arrows, called asphericity
of \(f\) when all the nerves are weakly contractible, does not give
the retracts.

\lead{A sphere from a contractible presheaf.}
The cancelled question on scan~6 asks whether the left adjoint
\(f_!\) at least preserves aspheric presheaves when \(f\) is aspheric.
In the book's example take categories with the indicated maps and a
final object \(e\) in each,
\[
 A:\quad x\xrightarrow{s}c\xrightarrow{u}d,\quad
 x\xrightarrow{t}d,\quad us\ne t,
 \qquad
 B:\quad x\overset{s}{\underset{t}{\rightrightarrows}}b .
\]
Let \(f\) identify \(c,d\) with \(b\), carry \(u\) to the identity
and preserve the other names. The three categories \(A/x,A/b,A/e\)
have final objects over \(x,d,e\), respectively.
In the middle case the two lifts at \(x\) go to \(d\) by \(us,t\).

A presheaf \(F\) is aspheric if the nerve of its category of elements
is weakly contractible. Form \(F=h_e\amalg_{h_c}h_e\).
Here \(h_c\to h_e\) is monic, and the nerve is two contractible nerves
glued along the contractible nerve of \(A/c\). Indeed, each chain
lies in one copy, determined by the label of its last object.
The intersection is a simplicial subset, so the union is a homotopy
pushout. By adjunction \(f_!\) carries representables to representables
and preserves this pushout. But in \(h_e\amalg_{h_b}h_e\) the gluing
uses only the \emph{image} of \(h_b\to h_e\). Its category of elements
is \(x\rightrightarrows b\), a circle on realization. Gluing two
contractible nerves along it gives the suspension \(S^2\).

The lost information can be seen at \(x\).
The pointwise left Kan extension uses arrows \(x\to f(a)\), in the
opposite direction to the test for asphericity, with the indexing
category then reversed for presheaves. Before reversal the comma
category has a final object over \(e\). The part where \(h_c\)
is nonempty consists of
\((x,\id)\to(c,s)\) and the isolated object \((c,t)\).
Thus the homotopy colimit of the gluing diagram at \(x\) gives two
contractible spaces glued along two points, a circle. Ordinary colimit
takes just its set of components. This explains the discrepancy without
any loss of information in the derived functor itself, since taking
homotopy colimits after left Kan extension in spaces is the same as
taking them directly over \(A^{\mathrm{op}}\).

\parttitle{Can one reverse excision?}
\route{105, \leaf{105}{52}{scan 52, pp.~16--17} and
\leaf{105}{53}{scan 53, p.~18}\quad
Proposition 23.12, p.~1186\quad
Theorem 23.14, p.~1190}

\noindent
Cover a small category \(X\) by two full sieves \(U,V\).
An arrow ending in either piece starts in it. Thus each chain of
arrows lies in a piece containing its last object. On taking nerves,
the square of the cover is a union along a simplicial subset,
hence a homotopy pushout. If \(U\cap V\to V\) is a weak homotopy
equivalence, so is \(U\to X\). Does the reverse implication hold?
It does for integral homology, since excision identifies the relative
homology of these two maps in every degree.

\lead{Where are the coefficients?}
On \leaf{105}{45}{manuscript p.~7} put \(A=U\cap V\).
To make \(A,U,V\) the fibers over \(0,a,b\) of an opfibration,
give each object of \(A\) three copies, with these three tags.
Objects outside \(A\) keep only their own tag \(a\) or \(b\).
In \(\overline X\) keep each arrow between copies whenever its
tags are ordered by \(0<a\) or \(0<b\), allowing equality.
The functor \(q\) forgetting tags has a left adjoint \(\alpha\)
choosing the least possible tag. Indeed every arrow \(x\to y\)
lifts uniquely from that copy of \(x\) to any given copy of \(y\)
\cite[Part~A.1]{ReverseNovember}.

The margin of \leaf{105}{46}{p.~9} raises the case of varying
coefficients. The cohomology square is cartesian for any presheaf
diagram on \(X\) by Proposition 23.8, p.~1182.
For a diagram on \(\overline X\), test the arrows from the middle
copy of each \(x\in A\) to its two outer copies. It comes from \(X\) up to isomorphism
exactly when it inverts these arrows. Indeed these are the only
nonidentity components of \(\alpha q\to\id\), and \(q\alpha=\id\).
One cannot simply replace one indexing category by the other.
Take \(X=U=V\) a point. A presheaf with two choices at each end
and one in the middle has four sections on \(\overline X\)
and one on restriction to \(X\) \cite[\S6, scan~46]{AstraSquares105}.

\lead{What the intersection can lose.}
Take the two loops and two relations of Hatcher
\cite[Example~2.38, p.~142]{Hatcher2002},
\[
 a^5=b^3=(ab)^2 .
\]
The two cellular columns \((5,-3)\) and \((-2,1)\) have determinant
\(-1\), so the presentation complex has the homology of a point.
Its fundamental group is nontrivial. Take \(a=(1\,4\,3\,2\,5)\)
and \(b=(1\,2\,3)\), so \(ab=(1\,5)(3\,4)\) from right to left.

GPT-6 Astra (OpenAI, ChatGPT Pro) gives the following finite model
\cite[Example~A.12 and Theorem~A.13]{TotalAstraCones}.
Cone the boundary polygons of the two words \(a^5b^{-3}\) and
\(b^3(ab)^{-2}\) from their centers. Identify the oriented boundary
edges according to the letters. The category \(P\) of the resulting
\(3+17+15\) faces includes a separate arrow for each incidence,
even for the two ends of the same loop. Its nerve subdivides the
complex, since a chain chooses a flag of faces in the final simplex.
Adjoin two incomparable cone points to \(P\), with one arrow from
each old object to each new one. The two single cones \(U,V\)
are sieves with intersection \(P\). Each has a final object.
Their union realizes the suspension of \(|P|\), simply connected by
van Kampen and acyclic by suspension homology. It is contractible
\cite[Corollary~4.33]{Hatcher2002}. Thus \(U\to X\) is a weak
equivalence, while \(P\to V\) is not. The book uses a punctured
Poincar\'e sphere for the same obstruction.

\lead{Which map is compared?}
On p.~17 Grothendieck compares maps of two spans. On p.~18 the three
tests are explicit. Test the map on the total categories, the middle
map, and the two outer maps together. The proposed axiom is that
any two tests imply the third. The two cones mapped to a point
disprove this for weak homotopy equivalences. The middle map fails.
The mark after \(f\) on p.~17 matters here. Reading the first test
as the map at \(a\) would give a different rule, failing even for
integral homology \cite[Part~A.3]{ReverseNovember}. Map
\(*\leftarrow\{x,y\}\to *\) to the span of points. Both outer maps
are identities, but the fold on \(H_0\) has kernel \(\Z\) and the
total map collapses a circuit to a tree.

For the total-map reading, reduced homology of the four mapping
cones proves the rule. They form a pointed homotopy pushout because
adjoining disjoint basepoints and taking cofibers preserve pushouts.
If \(C_0,C_a,C_b,C_1\) denote these cofibers in the order middle,
left, right and total, collapsing the ends of the double mapping
cylinder gives
\[
 C_a\vee C_b\longrightarrow C_1\longrightarrow\Sigma C_0 .
\]
The reduced homology sequence and the direct sum for a wedge give
all three implications, including degree zero. For the equivalence
of the edge and cube tests for basic localizers, see
\cite[Corollary~22.10 and Proposition~22.25]{TomeVIB}.

\clearpage
\section*{Texts and credits}
\addcontentsline{toc}{section}{Texts and credits}
{\small
The book references are to the accompanying edition of
\emph{The Pursuit of Stacks}, Book VI, Tome A, 1~January 2027.
Its chapter numbers and printed pages govern all references here.
The \publicvolume{working draft of 23~December} and its
\bookedition{edition notice} document the earlier text. Claude Opus 5.6 (Anthropic, effort max) wrote Chapters~6, 14,
18 and~22, the discussion of tame topology in Part Two
and the section on squares in Chapter~23, and rewrote
Chapters~17 and~19 from the earlier text by Gemini 4 Neon
(Google, extra high effort). Earlier arguments and examples from
Gemini also occur in the first part of the book. Claude Fable 5.2
(Anthropic, effort max) wrote Chapter~7. For Chapter~19 the book draws
on the work of GPT-6 Astra (OpenAI, ChatGPT Pro) and Claude Opus 5.5
(Anthropic, effort max). The equivalence at Proposition~19.67 is
proved in the book itself. The integral extension example and
the action in Proposition~19.69(b) are from Claude Opus 5.6.
The reading of the endpoint equations and the distinction between an
extension class and its group also draw on the work of GPT-6 Astra
(ChatGPT Pro, 19~November 2026).

The proof using a bisimplicial nerve is by Claude Opus~5.6.
The calculation by cuts follows the account by Codex in Chapter~16
of Tome~II.A. The example without degeneracies, the restriction
of the higher operations and the two Heisenberg classes are from
the comparison by Codex of Chapters~16 and~17 of that tome with
Chapter~18 here. The first cocycle occurs in the four-coordinate
group law in the latter chapter.

Manuscript references are to Alexander Grothendieck's papers in
the \href{https://grothendieck.umontpellier.fr/archives-grothendieck/}
{Fonds Alexandre Grothendieck, Montpellier}. We use Book~VI,
\emph{Stacks and derivators}, of the \archiveedition{archive edition},
edition~17, and the English text of file~136 and French transcription of
file~153 in Book~II.
The transcription and translation are AI-produced.
The page credits in Book~VI record inherited English for the pages
cited here. Earlier versions identify several stages. GPT-6.1 Sol
(OpenAI, max) translated the four cited pages of file~105 on
17~November 2026. Claude Opus 5.5 (Anthropic, high) carried changes
in the French into that English on 23~November. GPT-6.2 Sol
(OpenAI, max) supplied English versions of 134-8, scans~76, 81,
84 and~86 on 1~December and of the linked pages in 161-2, 161-3 and
114, scans~4--6, on 2~December. GPT-6 Astra (OpenAI, ChatGPT Pro)
worked on the English of 105, 114, 161-2 and 161-3 and translated
112, scan~3, and 134-8, scan~58, in the 3~December versions.
The later text often differs. These credits identify the earlier work
where an individual translator of the final wording is uncertain.
In Book~II the four linked
passages of file~136 were translated by GPT-6 Astra Pro (OpenAI,
ChatGPT Work, effort unspecified). Readings of the manuscripts
included work by GPT-6 Astra (OpenAI, ChatGPT Pro), Claude Opus 5.5
(Anthropic, effort max), Gemini 4 Neon (Google, extra high effort)
and Codex (OpenAI, GPT-6.2 Astra, max and extra high effort).
The openings in 134-2 and 134-3, the typescript passages from 134-6 to 134-8 and
the other page~350 in file~114 are in English.
The later calculations on scans~58, 76, 81, 84 and~86 of 134-8,
scan~3 of 112, scans~5--6 of 114 and scans~45--46 and~52--53 of
105 are in French.
Claude Opus 5.5 (effort high) collated the typescript where possible
with the \href{https://arxiv.org/abs/2111.01000v2}{electronic edition
by Mateo Carmona with the collaboration of Ulrik Buchholtz}
(21~November 2021), extending
\href{https://github.com/thescrivener/PursuingStacks}{the scrivener's 2015 edition}.

The moving point is from the comparison with Book~V by Codex
(OpenAI GPT-6.3 Astra, Ultra). Codex wrote this companion,
including the square, the interpolation and the comparison of the three
tests on pp.~488--489, the expanded proof for principal fibrations,
the binomial calculation, the two examples concerning tests of equivalence and
the comparison of the two deletion tests. Codex also supplied the reading
of the two intervals, the application of the graph example to smoothness
and the calculation of the circle at \(x\), the qualification of
Proposition~17.39(b) within the locally presentable case and the
application of the extension test to the exact adjunction. Codex also revised the accompanying book, including its
proofs on principal fibrations and the two linear tests, the
examples with torsion and the treatment of the reduced interval. The references
below distinguish published arguments, preprints and unpublished notes.
The \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0}
dedication applies only to rights we hold in our own contributions.
Rights in the original texts and other contributions remain with
their respective holders.
\par}

\clearpage
\begingroup\small
\setlength{\parskip}{0pt}
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{plain}
\bibliography{works}
\endgroup

\end{document}